\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=\textup{(\arabic*)},topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Heat pulses and electron sound in antimony crystals}
\author{Opus 5.6 and Teo 2.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In a metal with as many electrons as holes, such as antimony, the electrons, the holes and the phonons can form a single fluid, and Gurzhi and Kontorovich predicted in 1969 that there are waves of second sound in this fluid. We prove this from the conservation laws, for any rates of the collisions, and we compute the part of the heat which is carried by the waves, and the shape of the pulses. We classify the waves, and we prove that the pulses are positive, when there are losses of momentum, or recombination, or a slow exchange of momentum between electrons and phonons. For antimony at 8 K our model gives a speed of about 16 km/s along the trigonal axis, with the 2 moving pulses together carrying only about $0.4\%$ of the heat.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}\renewcommand{\numberline}[1]{\makebox[2em][l]{#1}}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

In a pure crystal at low temperatures the phonons collide mostly with each other, without losing their momentum, and the heat can propagate as a wave in the gas of phonons, called second sound \cite{gkr}. For seeing it, one heats one face of the crystal during a short time, and one looks at the temperature of the other face. In this way second sound was seen in bismuth by Narayanamurti and Dynes \cite{ndy}. Bismuth has very few electrons, about 1 for $10^5$ atoms, and there the heat is a matter of phonons.

Antimony is the neighbor of bismuth, with the same structure, and with 200 times more electrons. It is a metal with as many electrons as holes, one of each for about 600 atoms. The recent measurements of Jaoui et al.\ \cite{jfb}, \cite{jgs} show that in very pure crystals of antimony the electrons and the phonons are strongly coupled, and exchange their momentum much faster than they lose it. They call this a bifluid. This raises a natural question, namely what happens to a heat pulse in antimony.

As far as we know, such an experiment was never done. However, the theory of the waves in such a fluid is old. Gurzhi and Kontorovich found in 1969 that in a metal with as many electrons as holes there is a wave of second sound, that they called electron sound, where electrons, holes and phonons move together, and they computed its speed \cite{gko}. The electric forces do not stop this wave, because the electrons and the holes carry no total current when they move with the same velocity. The role of the recombination of electrons and holes was understood soon after by Olejnik \cite{ole}, who found that there are 2 intervals of frequencies for the waves, with a big speed for slow recombination, and a small one for fast recombination, and with a strong attenuation in between. More recent work on the fluids of electrons and phonons includes \cite{crs}, \cite{hlu}, \cite{lsc}, and for sound in a gas of electrons and holes we refer to \cite{luc}, \cite{svy}.

The name electron sound is also used for the waves seen in gallium by a group from Kharkov, starting from the 1990s, which propagate with about the Fermi velocity \cite{abb}, \cite{abf}, \cite{bbd}. These are excited by ultrasound, and the electrons and holes move there without dragging the phonons. We will see that they are the beginning of the same story, at short times, and we will compare them with a simple model. As for the wave from 1969, with the phonons moving too, we do not know any observation of it.

The speed of a wave does not say how much heat it carries, and this is what matters for a pulse. Our purpose here is to compute this, and then the whole pulse. We describe the crystal by the linear Boltzmann equation, without assuming that the crystal is isotropic, neither for the phonons, nor for the pockets of electrons and holes. We denote by $s$ the density of entropy, by $C$ the heat capacity, and by $M$ the matrix giving the density of momentum, when everything moves with the same small velocity. Our first result is as follows, with no assumption on the rates of the collisions, which can be arbitrarily small for some of the particles, as it happens for the phonons of low energy:

\begin{main}
Consider a metal with as many electrons as holes, whose collisions conserve the energy, the momentum, and the number of carriers in each pocket, and let $e$ be a direction. In the limit of long wavelengths, and long times, the following happen:
\begin{enumerate}
\item The waves have speed $c$ given by $c^2=c_0^2+c_1^2$, where $c_0^2=(M^{-1})_{ee}\,Ts^2/C$ is the square of the speed for fast recombination, and $c_1^2$ comes from the numbers of electrons and holes.

\item When a plane is heated, giving the same temperature to all the particles, the part $a=c_0^2/c^2$ of the heat is carried by the waves, in the $2$ directions together, and the rest has speed $0$.

\item When the numbers of electrons and holes are changed on a plane, without changing the energy, the part of this perturbation which is carried by the waves is $1-a$.
\end{enumerate}
\end{main}

The speeds in (1) are those of Gurzhi, Kontorovich and Olejnik, and our contribution here is a proof which uses only the conservation laws. What is new is (2) and (3). So, the faster the wave is, the less heat it carries. In a gas of phonons we have $c_1=0$, and all the heat is in the waves. In antimony at 8 K we have $c_0=1.0$ km/s and $c=15.7$ km/s, along the trigonal axis, so $a=0.4\%$, and almost all the heat stays near the heater, at the scale of the distances traveled by the waves. On the other hand, the pairs of electrons and holes travel almost entirely with the wave.

When the number $n$ of electrons is different from the number $p$ of holes there are no such waves, at long wavelengths. However, this happens in a gentle way, that we can compute exactly:

\begin{main}
Assume that $n\neq p$, that the collisions are as above, with rates which are not arbitrarily small, and that $e$ is a principal axis of $M$. Then the electric forces produce a loss of momentum, whose rate $\Gamma$ is the solution of an explicit equation, when this solution is smaller than the rates of the collisions, and
$$\Gamma\simeq\frac{(n-p)^2e_0^2\rho}{M}$$
for small $n-p$, where $e_0$ is the charge of the electron, and $\rho$ is the resistivity coming from the collisions between the particles.
\end{main}

For antimony this loss is very small, so the equality $n=p$ does not need to be exact. In \cite{gk2} Gurzhi and Kontorovich found that in a semiconductor with $n\neq p$ the wave has a small activation frequency, which is the other regime of the same equation.

Going back now to metals with $n=p$, there is a second way of seeing that the big speed $c$ is misleading, when it comes to heat. Let $m(t)$ be the mean square distance from the heated plane, at time $t$, with respect to the heat. We have:

\begin{main}
For any collisions conserving the energy, the momentum and the charge, and no other odd quantity, the number $m(t)/t^2$ is decreasing, and converges to $c_0^2$. In particular the limit does not depend on the recombination. If the momentum is lost with rate $\Gamma>0$, then $m(t)/2t$ is increasing, and its limit $D$, which can be infinite, satisfies $D\geq c_0^2/\Gamma$.
\end{main}

In other words, on average the heat always spreads with the small speed $c_0$, even when the signals travel with the speed $c$. This is compatible with Theorem A, because $a c^2=c_0^2$. Regarding now the shape of the pulse, for the simplest collisions, where everything which is not conserved relaxes with the same rate, we have:

\begin{main}
In the relaxation model, for a metal with $2$ types of pockets, a smooth heater, and $e$ being a symmetry axis which exchanges the pockets of each type, a heat pulse looks at long times as a sum of $3$ Gaussian pulses, namely $2$ small ones, with heat $a/2$ each, moving with speeds $\pm c$, and a big one with heat $1-a$, staying in place. Their variances grow linearly, and the error is $O(1/t)$.
\end{main}

In a true crystal the momentum is lost on impurities, and also on isotopes, because antimony has 2 of them, and the electrons and holes recombine. When these processes are slow with respect to the other collisions, we are led to a system of 3 equations, for which we obtain:

\begin{main}
Assume that the momentum is lost with rate $\Gamma\geq0$, and that the numbers of electrons and holes relax with rate $r>0$. Then the heat, at any time $t>0$, is a positive measure, supported on $[-ct,ct]$, which is the sum of the following $3$ parts:
\begin{enumerate}
\item $2$ fronts at $\pm ct$, with heat $\frac{a}{2}\,e^{-\lambda t}$ each, where $\lambda=(\Gamma+(1-a)r)/2$.

\item The heat which has not moved, namely $(1-a)e^{-art}$.

\item A positive density on $(-ct,ct)$.
\end{enumerate}
\end{main}

Thus the big part of the heat waits on the heater for a time of order $1/(ar)$, which is much longer than the time $1/r$ of the recombination, before starting to move. The same system appears in the theory of ballistic heat conduction, and the 3 singular parts, with their rates, were found there by Rukolaine \cite{ruk}, who considered the part which does not move as being unphysical, for a gas of phonons. In a metal with electrons and holes this part has a clear meaning, and what is new is the positivity of the rest. We will prove this in general, for the systems having one coupling, and we will see that it can fail when there are 2 couplings.

Regarding the waves, Olejnik had already described the 2 intervals of frequencies, and the possible disappearance of the lower one. We can say exactly when this happens, for waves having a given wavelength:

\begin{main}
In the same setting, let $g=\Gamma/r$, and consider the curve
$$a_*(g)=\frac{(1+g)^3}{9(1-g+g^2)}$$
which increases from $1/9$ to $1$, for $g\in[0,2]$. There are always waves at short wavelengths. There are $2$ separate windows of wavelengths, one with slow waves and one with fast waves, when $a$ is strictly between $g$ and $a_*(g)$, and only $1$ window when $a$ is outside the closed interval between them.
\end{main}

For $a<1/9$, which is the case of antimony, the condition for having 2 windows is $\Gamma<ar$, so for having the slow waves the recombination must be faster than the loss of momentum, by a big factor $1/a$. All this is for a fluid where everything moves with the same velocity. But the phonons are heavy, and the electrons and holes need some time for putting them into motion. Here we have:

\begin{main}
Assume that the phonons, with density of mass $M_{ph}$, and the electrons and holes, with density of mass $M_{el}$, exchange their momenta with a finite rate, without other losses, and that the entropy of the electrons and holes, and the heat carried by the waves, are negligible.
\begin{enumerate}
\item At short wavelengths there are waves of electrons and holes alone, with speed $c_{el}$, and at long wavelengths there are waves of the whole fluid, with speed $c=c_{el}\sqrt{M_{el}/(M_{el}+M_{ph})}$.

\item If $M_{ph}<8M_{el}$ there are waves at all wavelengths, if $M_{ph}=8M_{el}$ there is one exception, and if $M_{ph}>8M_{el}$ there is an explicit interval of wavelengths, between the above ones, where there are no waves.

\item The electrons and holes created by a pulse form, at any time, a positive measure, with $2$ fronts moving with speeds $\pm c_{el}$, which disappear exponentially, and with $2$ pulses moving with speeds $\pm c$ at long times.
\end{enumerate}
\end{main}

The number 8 is known from astrophysics. The same equation governs the waves in a gas which is partially ionized, where the ions must drag the neutral atoms, with an interval without waves first found by Kulsrud and Pearce \cite{kpe}, also in 1969, and with the critical ratio 8 being in \cite{scb}, and the sound in a gas which must drag dust \cite{dcl}. Our phonons play the role of the neutral atoms, or of the dust.

In antimony the 2 masses have ratio 8 at 3.4 K along the trigonal axis, and at 4.3 K in the orthogonal directions. The data in the literature allow us to say what can be seen. The slow waves, with speed $c_0$, are lost in the existing crystals of antimony, because their amplitude decreases by a factor $e$ after at most 0.06 mm. The wave from 1969 needs a crystal which is long enough, for the phonons to be dragged, and short enough, for the momentum not to be lost on impurities, and on the 2 isotopes of antimony. The rate of the dragging is not known, and we will compute the pulses for several values of it, at the end of the paper. If this rate is the one suggested by the thermal resistivity, the existing crystals are not good enough, with the best temperature being around 6 K, and the crystals made of only one isotope are better, but still at the limit.

The paper is organized as follows: in section 1 we collect the data on antimony, in sections 2--3 we discuss the collisions and the electric neutrality, in sections 4--5 we study the waves, and the heat that they carry, in section 6 we study the pulses at long times, in sections 7--9 we discuss the losses of momentum and the recombination, in section 10 we discuss the dragging of the phonons, and the experiments with gallium, and in sections 11--12 we go back to antimony.

\medskip

We would like to thank GPT for his careful report on an earlier version of this paper, and in particular for the results on the positivity of the pulses.

\section{Electrons and phonons in antimony}

Antimony has a trigonal axis, that we denote by $z$, and 3 binary axes orthogonal to it, one of them being denoted by $x$. Its Fermi surface consists of 3 pockets of one type, and 6 pockets of another type \cite{dva}, \cite{lal}. In the current interpretation the first ones contain electrons, and the second ones contain holes, and the computations show that the 6 pockets of holes are connected by thin necks \cite{fya}, \cite{lal}. We have
$$n=p=5.5\cdot10^{19}\ {\rm cm}^{-3}$$
and the relative difference between $n$ and $p$ is about $7\cdot10^{-4}$, as a fit of the magnetoresistance shows \cite{fya}. In comparison, there are $3.3\cdot10^{22}$ atoms in a cm$^3$. All the pockets are quite elongated. The cyclotron resonance gives the following mass tensors, in units of the mass of the free electron, for a pocket which is symmetric with respect to the plane $x=0$, the other ones being obtained by rotations and by $k\to-k$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&$m_{xx}$&$m_{yy}$&$m_{zz}$&$m_{yz}$\\
\hline
3 pockets, tilt $4^\circ$&0.093&1.14&0.093&0.082\\
\hline
6 pockets, tilt $36^\circ$&0.068&0.63&0.34&0.41\\
\hline
\end{tabular}
\end{center}

These are from \cite{dva}, where the names of the electrons and holes are exchanged, which will not matter for us. The Fermi energies are about $10^3$ K, so below 10 K the electrons and holes are very degenerate, and their velocities are about $4\cdot10^5$ m/s.

The heat capacity was measured several times below 4 K, with similar results \cite{bzg}, \cite{cul}, \cite{mta}, and we will use the values from \cite{mta}, coming from a fit below 1.1 K, which are as follows, with $T$ in K:
$$C=0.105\,T+0.210\,T^3\ {\rm mJ/mol\,K}$$

The first term comes from the electrons and holes, and the second one from the phonons, with a Debye temperature of 210 K. The 2 terms are equal at 0.7 K, so at several K the heat is in the phonons. The molar volume is 18.2 cm$^3$. Regarding the phonons, the elastic constants were measured at room temperature, and are as follows, in GPa \cite{dbr}:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$C_{11}$&$C_{12}$&$C_{13}$&$C_{14}$&$C_{33}$&$C_{44}$\\
\hline
101.3&34.5&29.2&20.9&45.0&39.3\\
\hline
\end{tabular}
\end{center}

From these constants the program {\tt elastic.py} finds a Debye speed of 2.12 km/s, corresponding to a Debye temperature of 203 K, close to the measured one. It finds as well the speeds of second sound that a gas of phonons alone would have, by the formula of Maris \cite{mas}, and these are 1.06 km/s in the directions orthogonal to the trigonal axis, and 0.99 km/s along it. For bismuth the same formula gives 0.66 km/s and 0.63 km/s \cite{bis}.

Now let us discuss the measurements of Jaoui et al.\ \cite{jfb}, \cite{jgs}. They used several crystals, with a resistivity at low temperatures which goes down to $9.8$ n$\Omega\,$cm. This corresponds to a free path of the electrons on impurities of $0.27$ mm. The collisions of the electrons between themselves give a free path of about $0.15$ mm at 10 K, growing as $T^{-2}$ when the temperature decreases, so that it is 0.6 mm at 5 K, with the estimates differing by a factor 1.6. Thus, in order for the collisions conserving the momentum to dominate, for the electrons, we need a temperature above 7 K or so. They also found that the phonons are scattered by the electrons down to 0.1 K, and that between 1 K and 15 K the collisions of the phonons with each other, which conserve the momentum, are important. Older work on the coupling of electrons and phonons in antimony includes \cite{bzg}, where it was found that the phonons having a wave number bigger than the diameter of the pockets are not scattered directly by the electrons.

We also need to know how fast the electrons and holes recombine. An electron must go from one type of pocket to the other one, which are far away from each other in the space of wave vectors, and so it needs the help of a phonon with a big wave vector, and there are few of them at low temperatures. We have not found the value for antimony. For bismuth, the time of recombination was measured by Lopez \cite{lop}, who found about $10^{-8}$ s below 3 K, and a fast decrease above 6 K.

Finally, antimony has 2 isotopes, namely 121, with abundance $57\%$, and 123, with abundance $43\%$. This is an important difference with bismuth, which has only 1 isotope. Crystals enriched in one isotope do exist, and were used for measuring the heat capacity \cite{skc}.

Here is the experiment that we have in mind. The heater and the thermometer are on 2 opposite faces of the crystal, and we will see that there are 2 very different things which can arrive:

\begin{center}
\begin{tikzpicture}[scale=.95]
\fill[brown!12] (0,0) rectangle (8,2.6);
\fill[magenta] (-.18,0) rectangle (0,2.6);
\fill[blue] (8,0) rectangle (8.18,2.6);
\draw (0,0) rectangle (8,2.6);
\node[magenta] at (-1.1,1.3){\small heater};
\node[blue] at (9.5,1.3){\small thermometer};
\draw[brown,very thick] plot[domain=0:3.2,samples=80] (\x,{.5+1.5*exp(-\x*\x*1.3)});
\draw[magenta,very thick] plot[domain=4.6:6.8,samples=80] (\x,{.5+.28*exp(-(\x-5.7)^2*9)});
\draw[->,magenta] (6.2,1.05)--(7.2,1.05);
\node at (2.5,1.75){\small heat which stays};
\node at (5.55,1.45){\small wave, speed $c$};
\draw[<->] (0,-.3)--(8,-.3) node[midway,below]{\small $L$};
\end{tikzpicture}

\smallskip

{\footnotesize A heat pulse in antimony. The size of the wave is exaggerated.}
\end{center}

In what follows we forget about antimony, until section 11, and we do the mathematics of such a fluid.

\section{Collisions and conserved quantities}

We consider a crystal having phonons, and electrons in finitely many closed pockets, which are of 2 kinds: those containing electrons, and those containing holes, meaning that the states inside are empty. We denote by $X$ the space of modes, which are the pairs formed by a branch of phonons, or a pocket, and a wave vector $k$. For a mode of a pocket, $k$ is measured from the center of the pocket. We denote by $\varepsilon$ the energy, which for the electrons is measured from the Fermi level, and by $v=\partial\varepsilon/\partial k$ the velocity, with $\hbar=1$. We use units with $k_B=1$.

Let $f_0(\varepsilon)$ be the equilibrium distribution at temperature $T$, which is that of Bose for the phonons, and of Fermi for the electrons. We use on $X$ the measure
$$d\mu=-\frac{\partial f_0}{\partial\varepsilon}\cdot\frac{dk}{(2\pi)^3}$$
with a factor 2 for the spin of the electrons, and the corresponding scalar product $\left<\phi,\psi\right>$ on $L^2(X)$. A distribution close to equilibrium is written as $f_0-\frac{\partial f_0}{\partial\varepsilon}\phi$, with $\phi\in L^2(X)$, and so $\phi=\varepsilon\,\delta T/T$ for a change of temperature, $\phi=\delta\mu$ for a change of chemical potential, and $\phi=k\cdot u$ for a motion with velocity $u$. We denote by $1_a$ the function which is 1 on the pocket $a$ and 0 elsewhere, and we set $o=\sum_a1_a$, which is 1 on all the electrons, and 0 on the phonons. Finally, we set $\sigma_a=1$ for the pockets of electrons, and $\sigma_a=-1$ for the pockets of holes, and we denote by $n_a$ the density of electrons, respectively of holes, in the pocket $a$.

We assume that the crystal is symmetric under $k\to-k$, which can exchange the pockets, so that $\varepsilon$ is even, and $v,k$ are odd. We also assume that the centers of the pockets are chosen such that $\left<k,1_a\right>=0$ for any $a$, and that $v$ is bounded. Finally, we assume that the occupied modes of the phonons are far from the boundary of the Brillouin zone, and that the thermal excitations of the pockets are far from their ends, so that we can integrate by parts in $k$, with no boundary terms. This is fine at low temperatures, where we can think of $k$ as being in $\mathbb R^3$. Everything will follow from:

\begin{proposition}
Under the above assumptions, with no other condition on the energies, we have
$$\left<k_i,v_j\varepsilon\right>=\delta_{ij}Ts\quad,\quad\left<k_i,v_j1_a\right>=\delta_{ij}\sigma_an_a\quad,\quad\left<v_j,F(\varepsilon)1_a\right>=0$$
with $s$ being the density of entropy, and with $F$ being any polynomial.
\end{proposition}

\begin{proof}
Let $\eta(\varepsilon)$ be the entropy of a mode. We have $\eta'(\varepsilon)=\varepsilon f_0'(\varepsilon)/T$, both for bosons and for fermions, and so $-\varepsilon f_0'(\varepsilon)v_j=-T\partial\eta/\partial k_j$. By integrating by parts against $k_i$ we obtain $\delta_{ij}T$ times the integral of $\eta$, which is the first formula. For the second formula, $-f_0'(\varepsilon)v_j=-\partial f_0/\partial k_j$, and for a pocket of electrons the integration by parts gives $\delta_{ij}n_a$. For a pocket of holes we use $f_0-1$ instead of $f_0$, which vanishes far away from the center, and we obtain $-\delta_{ij}n_a$. In the third formula we integrate the gradient of a function vanishing far away.
\end{proof}

Observe that the anisotropy of the crystal plays no role in these formulas. For the phonons alone, the first one is due to Maris \cite{mas}. Now let us introduce the collisions. The linear Boltzmann equation is
$$\frac{\partial\phi}{\partial t}+v\cdot\nabla\phi-\mathcal E\cdot v\,o=-\Omega\phi$$
with $\mathcal E$ being the electric field, multiplied by the charge of the electron, and with $\Omega$ being the collision operator. We will use the following notions:

\begin{definition}
The collisions are described by a bounded positive operator $\Omega$ on $L^2(X)$, commuting with $k\to-k$, whose kernel is denoted $K$.
\begin{enumerate}
\item We say that $\Omega$ is conservative when $K$ is spanned by $\varepsilon$, by the functions $1_a$, and by $k_1,k_2,k_3$.

\item We say that $\Omega$ has a gap when its restriction to the orthogonal of $K$ is invertible.

\item We are in the relaxation model, with rate $\gamma>0$, when $\Omega=\gamma(1-P)$, with $P$ being the projection on this space $K$.
\end{enumerate}
\end{definition}

Thus, for conservative collisions we neglect the change of the total wave vector, and the jumps between the pockets. We will add them later, as perturbations. In the relaxation model everything which is not conserved relaxes with the same rate.

The true collisions have no gap, because the rates vanish for the phonons of low energy. Our main results on the waves will not need this assumption, and we will use it only for the next order, namely for the damping, and for the precise shape of the pulses. For a gas of phonons, the effect of the phonons of low energy on this next order was studied in \cite{bis}.

We will use the matrix $M_{ij}=\left<k_i,k_j\right>$. If all the particles move with the same small velocity $u$, we have $\phi=k\cdot u$, and the density of momentum is $Mu$. So, $M$ is the density of mass of our fluid, which is a matrix, because the crystal is anisotropic. It is the sum of the contributions of the phonons and of the pockets. As an example, for an ellipsoidal pocket with mass tensor $m$, we have $k=mv$, and by Proposition 2.1 its contribution is
$$\left<k_i,k_j\right>=\sum_lm_{jl}\left<k_i,v_l\sigma_a1_a\right>=n_am_{ij}$$
at any temperature. For a pocket of holes we have $k=-mv$, and the same formula.

\section{Neutrality and compensated metals}

We are interested in plane pulses, so let us fix a unit vector $e$, and denote by $v_e,k_e$ the components in this direction. We look for functions depending only on the coordinate $x$ in the direction $e$, and we take the Fourier transform in this variable.

At the frequencies that we are interested in, the electric forces do not allow any charge to appear. The density of charge is given by $\left<\phi,o\right>$, and the current by $\left<\phi,v_eo\right>$, and both must vanish, so the electric field takes the value which is needed for this. So, let $H$ be the space of the functions which are orthogonal to $o$ and to $v_eo$, and let $P_H$ be the projection on it. We have:

\begin{proposition}
For a neutral metal, the evolution of a plane pulse of wave number $q$ is given by
$$\phi(t)=e^{-t(iqA+\Omega_H)}\phi(0)\quad,\quad A=P_Hv_eP_H\quad,\quad\Omega_H=P_H\Omega P_H$$
on the space $H$. If $\Omega$ is conservative, the kernel of $\Omega_H$ is $K\cap H$, and this space contains the momentum $k_e$ precisely when there are as many electrons as holes.
\end{proposition}

\begin{proof}
The functions $o$ and $v_eo$ are orthogonal, by Proposition 2.1. The equation is $\phi'=-(iqv_e+\Omega)\phi+\beta v_eo$, with $\beta$ being the electric field. We have $\Omega o=0$, so $\left<\phi',o\right>=-iq\left<\phi,v_eo\right>=0$, and the density of charge remains 0. The number $\beta$ is such that $\phi'$ is orthogonal to $v_eo$, which means that we apply $P_H$ to the rest, and we obtain the first assertion. If $\phi\in H$ and $\Omega_H\phi=0$ then $\left<\Omega\phi,\phi\right>=0$, so $\phi\in K$, because $\Omega$ is positive. Finally, $\left<k_e,o\right>=0$ by the choice of the centers, and $\left<k_e,v_eo\right>=\sum_a\sigma_an_a$, which is the number of electrons minus the number of holes.
\end{proof}

This is the condition found by Gurzhi and Kontorovich \cite{gko}. When there are more electrons than holes, a motion of the whole fluid is an electric current, and the electric forces stop it. A metal having as many electrons as holes is called compensated. In this case we denote by $n$ the total density of electrons, which is equal to the one of holes.

Let $S$ be the space of the functions in $span(\varepsilon,1_a)$ which are orthogonal to $o$. These functions describe the changes of temperature, and of numbers of carriers, which keep the charge neutral. By Proposition 2.1 they are orthogonal to $v_eo$ too. The functions $k_i$ are orthogonal to $S$, by symmetry. In the compensated case the conserved quantities are $K\cap H=S\oplus span(k_1,k_2,k_3)$, and without compensation $k_e$ is missing here. The following linear form on $S$ will be the key to all our computations:

\begin{proposition}
For any $s\in S$ we have $\left<v_es,k_i\right>=\delta_{ie}l(s)$, where $l$ is the linear form on $S$ given by
$$l\Big(\alpha\varepsilon+\sum_a\beta_a1_a\Big)=\alpha Ts+\sum_a\beta_a\sigma_an_a$$
and we have $\left<v_es,s'\right>=0$ for any $s,s'\in S$, and $\left<v_ek_i,k_j\right>=0$ for any $i,j$.
\end{proposition}

\begin{proof}
Here the index $e$ refers to the coordinates where $e$ is one of the axes. The first assertion follows from the first 2 formulas in Proposition 2.1. The second assertion follows from the third formula there, because $ss'$ is a function of $\varepsilon$, on each pocket, and on the phonons. The third assertion holds because $v_ek_ik_j$ is odd.
\end{proof}

The number $l(s)$ is the pressure which is created by the change $s$. For the temperature this is the thermal pressure, proportional to the entropy, and for the electrons and holes this is the pressure of a degenerate gas. It does not depend on the shape of the pockets, or on the direction.

Let us see now what happens when the compensation is not perfect. We denote by $\nu$ the number of electrons minus the number of holes. Let $j$ be the component of $v_eo$ which is orthogonal to $K$, and consider the function $\sigma(z)=\left<(\Omega-z)^{-1}j,j\right>$, defined for $z<\gamma_0$, with the inverse being taken on the orthogonal of $K$, where $\gamma_0$ is the gap of $\Omega$, meaning the bottom of the spectrum on the orthogonal of $K$. The number $\sigma(0)$, multiplied by the square of the charge, is the conductivity of a compensated metal, whose carriers relax only by collisions between the particles, in the absence of any motion of the whole fluid. We have:

\begin{theorem}
Assume that $\Omega$ is conservative, with gap $\gamma_0$, that $e$ is a principal axis of $M$, with eigenvalue $M_e$, and that $\nu\neq0$ and $j\neq0$. Then the operator $\Omega_H$ has at most $1$ eigenvalue in $(0,\gamma_0)$, which is the slow rate $\Gamma$ for the decay of the momentum, and which is the unique solution there, if there is one, of the equation
$$\Gamma\sigma(\Gamma)=\frac{\nu^2}{M_e}$$
and $\Gamma\simeq\nu^2/(M_e\sigma(0))$ for $\nu$ small, when $\gamma_0$ and $\sigma(0)$ stay away from $0$. In the relaxation model we have $\Gamma=\gamma\nu^2/(M_e||v_eo||^2)$, for any $\nu$.
\end{theorem}

\begin{proof}
By Proposition 2.1 the function $v_eo$ is orthogonal to $\varepsilon,1_a$, and to $k_i$ with $i\neq e$, and $\left<v_eo,k_e\right>=\nu$. Thus $v_eo=(\nu/M_e)k_e+j$. An eigenvector of $\Omega_H$, for an eigenvalue $z\in(0,\gamma_0)$, is a function $\phi\in H$ with $(\Omega-z)\phi=\beta v_eo$, the component on $o$ being 0, because $\Omega o=0$. If $\beta=0$ then $\phi=0$, so we can take $\beta=1$, and
$$\phi=(\Omega-z)^{-1}v_eo=-\frac{\nu}{zM_e}\,k_e+(\Omega-z)^{-1}j$$
and the condition $\left<\phi,v_eo\right>=0$ is $z\sigma(z)=\nu^2/M_e$. The function $z\sigma(z)$ is strictly increasing on $[0,\gamma_0)$, and vanishes at 0, which gives the uniqueness, and the estimate for small $\nu$, because $\sigma(z)\to\sigma(0)$. In the relaxation model $\sigma(z)=||j||^2/(\gamma-z)$, with $||j||^2=||v_eo||^2-\nu^2/M_e$, and the equation gives $z||v_eo||^2=\gamma\nu^2/M_e$.
\end{proof}

With $e_0$ being the charge of the electron, and with $\rho=1/(e_0^2\sigma(0))$ being the resistivity, we have thus $\Gamma\simeq\nu^2e_0^2\rho/M_e$. This has a simple interpretation, because the force on a fluid having charge density $\nu e_0$, and moving with velocity $u$, is $\nu e_0\mathcal E$, where the field $\mathcal E=-\rho\nu e_0u$ is the one which cancels the current. If the electric polarization is taken into account, with dielectric constant $\epsilon$, and with $\rho$ not depending on the frequency, then $1/\rho$ is replaced by $1/\rho+\epsilon p$, for a motion in $e^{pt}$, and the equation becomes
$$\epsilon p^2+\frac{p}{\rho}+\frac{\nu^2e_0^2}{M_e}=0$$

For metals $\rho$ is small, and we have the above decay. In the opposite case there are oscillations, with a frequency proportional to $\nu$, and this is the soft branch of plasma oscillations, found for semiconductors in \cite{gk2}. The program {\tt conserve.py} checks the equation $\Gamma\sigma(\Gamma)=\nu^2/M_e$ on a model with rates depending on the energy, for $\nu$ going up to half of the number of electrons.

\section{The speeds of the waves}

We compute now the waves, for long wavelengths. The collisions are then much faster than the waves, and the idea is that they keep the system inside the space of conserved quantities. Here is the precise statement, where the operator $Y$ contains the free flight, and also possible slow collisions, and where the point is that no gap is needed:

\begin{theorem}
Let $\Omega,Y$ be bounded operators on a Hilbert space, with $\Omega$ being positive, having a finite dimensional kernel $K_0$, with projection $P_0$, and with the real part of $Y$ being positive. Then for any $\phi\in K_0$ we have
$$e^{-t(N\Omega+Y)}\phi\to e^{-tP_0YP_0}\phi$$
in norm, for $N\to\infty$, uniformly for $t$ in a bounded interval.
\end{theorem}

\begin{proof}
Results of this type are known as strong damping limits \cite{sal}, and here is a short proof. Let $\phi_N(t)$ be the vector on the left, and let $R\geq0$ be the real part of $Y$.

{\em Step 1.} The derivative of $||\phi_N||^2$ is $-2N\left<\Omega\phi_N,\phi_N\right>-2\left<R\phi_N,\phi_N\right>$. Thus $||\phi_N(t)||\leq||\phi||$, and the integral of $\left<\Omega\phi_N,\phi_N\right>$ over $[0,t_0]$ is at most $||\phi||^2/(2N)$. So, $\Omega^{1/2}\phi_N\to0$ in the space $L^2$ of functions on $[0,t_0]$ with values in our Hilbert space. Any weak limit point of $(1-P_0)\phi_N$ in this space is then in the kernel of $\Omega$, and orthogonal to it, and so it is 0. We conclude that $(1-P_0)\phi_N\to0$ weakly.

{\em Step 2.} Let $\alpha_N=P_0\phi_N$. By using $P_0\Omega=0$ we have
$$\alpha_N(t)=\phi-\int_0^tP_0Y\alpha_N(y)dy-\int_0^tP_0Y(1-P_0)\phi_N(y)dy$$
and the last term converges to 0, by Step 1. The functions $\alpha_N$ have values in a finite dimensional space, and bounded derivatives, so they have uniform limit points, and any such limit $\alpha$ satisfies $\alpha'=-P_0Y\alpha$ and $\alpha(0)=\phi$. Thus $\alpha_N(t)\to\alpha(t)=e^{-tP_0YP_0}\phi$, uniformly.

{\em Step 3.} Since $\phi_N\to\alpha$ weakly, the integral of $\left<R\phi_N,\phi_N\right>$ on $[0,t]$ is asymptotically at least that of $\left<R\alpha,\alpha\right>$. By Step 1 the upper limit of $||\phi_N(t)||^2$ is then at most
$$||\phi||^2-2\int_0^t\left<R\alpha(y),\alpha(y)\right>dy=||\alpha(t)||^2$$
and since $||(1-P_0)\phi_N(t)||^2=||\phi_N(t)||^2-||\alpha_N(t)||^2$, this converges to 0. The same argument works for numbers $t_N$ converging to $t$, and this gives the uniformity.
\end{proof}

We apply this to our fluid. For $S$ as above, let $w\in S$ be the vector satisfying $l(s)=\left<s,w\right>$ for any $s\in S$. Also, let $\kappa$ be the combination of $k_1,k_2,k_3$ satisfying $\left<k_i,\kappa\right>=\delta_{ie}$, which is $\kappa=\sum_i(M^{-1})_{ie}k_i$, and has $||\kappa||^2=(M^{-1})_{ee}$. The speed in the following result is the one computed by Gurzhi and Kontorovich \cite{gko}, in different notations, from the equations of hydrodynamics:

\begin{theorem}
Assume that the collisions are conservative, with no assumption on their rates, and let $q\to0$, with $q>0$, at times $t=\tau/q$, with $\tau\geq0$ being bounded.
\begin{enumerate}
\item In a compensated metal, $e^{-t(iqA+\Omega_H)}$ converges on $K\cap H$ to the unitary group which multiplies by $e^{\mp ic\tau}$ the unit vectors $\chi_\pm=(w/||w||\pm\kappa/||\kappa||)/\sqrt2$, where
$$c^2=||w||^2(M^{-1})_{ee}$$
and which is the identity on the orthogonal of $w$ in $S$, and on the orthogonal of $\kappa$ in $span(k_1,k_2,k_3)$.

\item If the metal is not compensated, the limit is the identity, so there are no waves.
\end{enumerate}
\end{theorem}

\begin{proof}
We have $t(iqA+\Omega_H)=\tau(iA+\Omega_H/q)$, so we can use Theorem 4.1, with $N=1/q$ and $Y=iA$, and with the kernel of $\Omega_H$ being $K\cap H$, by Proposition 3.1. The limit is $e^{-i\tau P_0AP_0}$, and we must compute $P_0AP_0$. In the compensated case, by Proposition 3.2, this operator sends $s\in S$ to $l(s)\kappa=\left<s,w\right>\kappa$, and sends $k_i$ to $\delta_{ie}w$. Thus it vanishes on the orthogonals in (1), and it exchanges the unit vectors $w/||w||$ and $\kappa/||\kappa||$, up to the factor $||w||\cdot||\kappa||=c$. In the other case, $K\cap H$ is spanned by $S$ and by the functions $k_i$ with $i$ orthogonal to $e$, and $P_0AP_0=0$, by the same proposition.
\end{proof}

Thus, the prediction from 1969 is correct, for any collisions having only the usual conserved quantities, and both directions of the condition $n=p$ hold. When there is a gap we have more, by perturbation theory. For small $q$, the modes which do not decay fast are the 2 waves, whose eigenvalues are $\pm iqc-q^2G+O(q^3)$, with $G=\left<\Omega_H^{-1}\eta,\eta\right>$, where $\eta$ is the component of $A\chi_+$ on the orthogonal of $K\cap H$, and the other ones, whose eigenvalues are $O(q^2)$.

We have tested Theorem 4.2 on a model with isotropic phonons, electrons and holes, by using the program {\tt conserve.py}, with the rates of the phonons being constant, or vanishing as $\varepsilon^2$, or as $\varepsilon^4$, at low energy. The biggest differences between the computed heat pulse, and its limit in Theorem 5.1 below, for $\tau=1,3,6$, are as follows:
\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&$q=10^{-1}$&$q=10^{-2}$&$q=10^{-3}$&$q=10^{-4}$\\
\hline
constant rates&0.1949&0.0226&0.0023&0.0002\\
\hline
rates in $\varepsilon^2$&0.2059&0.0248&0.0026&0.0003\\
\hline
rates in $\varepsilon^4$&0.2225&0.0344&0.0055&0.0009\\
\hline
\end{tabular}
\end{center}

So the convergence is slower when the rates vanish quickly, as expected. In the computation the phonons have finitely many energies, with the smallest rate being $3\cdot10^{-8}$ in the last case.

We can see here that the anisotropy of the crystal enters only via the matrix $M$. In practice we need to know $||w||$, and for this purpose we choose a good basis of $S$. The change of temperature which keeps the crystal neutral, with the chemical potential being the same for all the carriers, is
$$\varepsilon_0=\varepsilon-\frac{\left<\varepsilon,o\right>}{\left<o,o\right>}\,o$$
and we have $||\varepsilon_0||^2=TC$, where $C$ is the heat capacity of the neutral crystal, with the electrons and the holes being in equilibrium. We have as well $l(\varepsilon_0)=Ts$, because $l(o)=0$. We will often assume that all the pockets of electrons are equivalent, by the symmetries of the crystal, and the same for the pockets of holes. We say in this case that there are 2 types of pockets. The functions in $S$ having these symmetries are then spanned by $\varepsilon_0$, and by one more vector $h$, orthogonal to it. We obtain:

\begin{theorem}
Assume that we are in a compensated metal, with conservative collisions.
\begin{enumerate}
\item We have $c^2\geq c_0^2$, where $c_0^2=(M^{-1})_{ee}\,Ts^2/C$.

\item For $2$ types of pockets we have $c^2=c_0^2+c_1^2$, with $c_1^2=(M^{-1})_{ee}\,l(h)^2/||h||^2$.

\item If moreover the electrons and holes are degenerate, $c_1^2\simeq(M^{-1})_{ee}\,n^2(1/g_1+1/g_2)$, with $g_1,g_2$ being the densities of states of the electrons, and of the holes.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By definition of $w$, the number $||w||^2$ is the supremum of $l(s)^2/||s||^2$, over $s\in S$, and for $s=\varepsilon_0$ we obtain $(Ts)^2/(TC)=Ts^2/C$.

(2) The vector $w$ has the symmetries of the crystal, so $||w||^2$ is the sum of the numbers $l(s)^2/||s||^2$ for $s=\varepsilon_0,h$, which are orthogonal.

(3) Let $1_1,1_2$ be the functions which are 1 on the electrons, respectively on the holes, and 0 elsewhere. We have $\left<1_1,1_1\right>=g_1$ and $\left<1_2,1_2\right>=g_2$. For degenerate particles, $\left<\varepsilon,1_1\right>$ and $\left<\varepsilon,1_2\right>$ are of second order in $T$, so we can take $h=1_1/g_1-1_2/g_2$, which is orthogonal to $o$. We have then $||h||^2=1/g_1+1/g_2$ and $l(h)=n||h||^2$, which gives the result.
\end{proof}

The speed $c_0$ has a simple meaning. If the electrons can pass quickly from one pocket to another, including from the electrons to the holes, then the only conserved quantities in $S$ are the multiples of $\varepsilon_0$, and the same computation as above gives $c_0$. These are the 2 limit speeds of Olejnik \cite{ole}. At high temperatures most of the momentum is carried by the phonons, whose mass density grows as $T^4$, and $c_0$ approaches the speed of second sound for the phonons alone. Regarding $c$, we have the following bound:

\begin{proposition}
Assume that $e$ is a principal axis of the mass matrices of the phonons, and of the carriers, with eigenvalues $M_{ph},M_{el}$, and let $c_{ph}$ and $c_{el}$ be the speeds of the waves for the phonons alone, and for the carriers alone. Then
$$c^2\leq\frac{M_{ph}c_{ph}^2+M_{el}c_{el}^2}{M_{ph}+M_{el}}$$
and so the speed of the mixture is at most the biggest of the $2$ speeds.
\end{proposition}

\begin{proof}
We have $l=l_{ph}+l_{el}$, and $||s||^2$ is the sum of the contributions $||s||_{ph}^2$ and $||s||_{el}^2$. By Cauchy-Schwarz $(l_{ph}(s)+l_{el}(s))^2\leq(\lambda_{ph}+\lambda_{el})||s||^2$, with $\lambda_{ph},\lambda_{el}$ being the suprema of $l_{ph}(s)^2/||s||_{ph}^2$ and $l_{el}(s)^2/||s||_{el}^2$. For the carriers alone we can add multiples of $o$ to $s$ without changing $l_{el}(s)$, so the supremum is the one over the neutral $s$. By Theorem 4.2 these suprema are $M_{ph}c_{ph}^2$ and $M_{el}c_{el}^2$, and $c^2\leq(\lambda_{ph}+\lambda_{el})/(M_{ph}+M_{el})$.
\end{proof}

Here is a picture of the speeds in antimony, in the directions orthogonal to the trigonal axis, by using the data from section 1, with the details being explained in section 11. Above 3 K the fast speed decreases as $T^{-2}$, and the slow one is close to the speed of the phonons alone, which is the dashed line:

\begin{center}
\begin{tikzpicture}[xscale=.95,yscale=1.3]
\draw[->] (1,-.6)--(10.5,-.6) node[right]{\small K};
\draw[->] (1,-.6)--(1,2.6) node[above]{\small km/s};
\foreach \x in {2,4,6,8,10} \draw (\x,-.56)--(\x,-.64) node[below]{\small \x};
\foreach \y/\l in {0/1,1/10,2/100} \draw (1.06,\y)--(.94,\y) node[left]{\small \l};
\draw[dashed] (1,.0233)--(10,.0233);
\draw[blue,very thick] plot coordinates {(1.00,-0.4840)(1.25,-0.3750)(1.50,-0.2830)(1.75,-0.2060)(2.00,-0.1440)(2.25,-0.0950)(2.50,-0.0580)(2.75,-0.0320)(3.00,-0.0120)(3.25,0.0020)(3.50,0.0110)(3.75,0.0180)(4.00,0.0230)(4.25,0.0260)(4.50,0.0280)(4.75,0.0290)(5.00,0.0300)(5.25,0.0310)(5.50,0.0310)(5.75,0.0310)(6.00,0.0310)(6.25,0.0310)(6.50,0.0310)(6.75,0.0310)(7.00,0.0300)(7.25,0.0300)(7.50,0.0300)(7.75,0.0300)(8.00,0.0300)(8.25,0.0290)(8.50,0.0290)(8.75,0.0290)(9.00,0.0290)(9.25,0.0280)(9.50,0.0280)(9.75,0.0280)(10.00,0.0280)};
\draw[magenta,very thick] plot coordinates {(1.00,2.2120)(1.25,2.2050)(1.50,2.1930)(1.75,2.1730)(2.00,2.1470)(2.25,2.1140)(2.50,2.0740)(2.75,2.0310)(3.00,1.9840)(3.25,1.9360)(3.50,1.8870)(3.75,1.8390)(4.00,1.7920)(4.25,1.7460)(4.50,1.7010)(4.75,1.6580)(5.00,1.6170)(5.25,1.5770)(5.50,1.5390)(5.75,1.5020)(6.00,1.4660)(6.25,1.4320)(6.50,1.3980)(6.75,1.3660)(7.00,1.3360)(7.25,1.3060)(7.50,1.2770)(7.75,1.2490)(8.00,1.2210)(8.25,1.1950)(8.50,1.1690)(8.75,1.1450)(9.00,1.1200)(9.25,1.0970)(9.50,1.0740)(9.75,1.0520)(10.00,1.0300)};
\node[magenta] at (6.6,1.75){\small $c$};
\node[blue] at (6.6,.26){\small $c_0$};
\end{tikzpicture}

\smallskip

{\footnotesize The speed $c$ for slow recombination, and $c_0$ for fast recombination, in antimony.}
\end{center}

The phonons and the carriers can also exchange their momentum slowly, when compared to the duration of the experiment. We will discuss this at the end of the next section, and then in section 10.

\section{The heat carried by waves}

We discuss now the heat pulses. We heat the plane $x=0$ at time 0, by giving the same temperature to all the particles, with the charge remaining neutral, which means that $\phi(0)$ is a multiple of $\varepsilon_0$. What we measure is the energy. Since the total charge vanishes, the energy is given by the scalar product with $\varepsilon_0$, and so, when the total heat is normalized to be 1, its density $E(x,t)$ has the following Fourier transform:
$$E(q,t)=\left<e^{-t(iqA+\Omega_H)}\widehat\varepsilon,\widehat\varepsilon\,\right>\quad,\quad\widehat\varepsilon=\frac{\varepsilon_0}{||\varepsilon_0||}$$

For 2 types of pockets we also consider the perturbations which are multiples of $h$, and which change the numbers of electrons and holes, by the same amount, at fixed energy. We set $\widehat h=h/||h||$, and we call imbalance the scalar product with $\widehat h$. We have:

\begin{theorem}
Assume that we are in a compensated metal, with conservative collisions, and let $q\to0$, $t\to\infty$, with $qt$ being bounded.
\begin{enumerate}
\item For a heat pulse we have $E(q,t)-a\cos(cqt)-(1-a)\to0$, with $a=c_0^2/c^2$.

\item For $2$ types of pockets, and for a pulse of imbalance, the same happens for the imbalance, with $a$ replaced by $1-a$.

\item For a heat pulse, the imbalance is asymptotically $\sqrt{a(1-a)}\,(\cos(cqt)-1)$, up to a sign coming from $h$, and the heat after a pulse of imbalance is given by the same formula.
\end{enumerate}
\end{theorem}

\begin{proof}
We use Theorem 4.2, with $\widehat\varepsilon\in K\cap H$. We have
$$\left<\widehat\varepsilon,\chi_\pm\right>^2=\frac{\left<\varepsilon_0,w\right>^2}{2||\varepsilon_0||^2||w||^2}=\frac{l(\varepsilon_0)^2}{2TC||w||^2}=\frac{Ts^2/C}{2||w||^2}=\frac{c_0^2}{2c^2}$$
which gives (1). For 2 types of pockets, the vector $w/||w||$ is $\sqrt a\,\widehat\varepsilon\pm\sqrt{1-a}\,\widehat h$, and we can choose the sign of $h$ such that we have $+$ here. Thus the vector $\widehat h$ has components $\sqrt{(1-a)/2}$ on $\chi_\pm$, which gives (2). Since $\widehat\varepsilon$ and $\widehat h$ are orthogonal, the product of their components on the rest of $S$ is $-\sqrt{a(1-a)}$, and we obtain (3).
\end{proof}

In terms of the position, (1) says that the law of $x/t$ converges to a law having mass $a/2$ at $\pm c$, and mass $1-a$ at 0. The imbalance is not exactly the number of pairs of electrons and holes, because a change of temperature, at equilibrium, changes this number too. If the projection of $1_1$ on $H$ is $\beta\widehat\varepsilon+\beta'\widehat h$, then for a pulse of imbalance the part of the number of pairs which moves is $1-a+(\beta/\beta')\sqrt{a(1-a)}$. For degenerate carriers $\beta/\beta'$ is small, and for antimony at 8 K it is about $5\cdot10^{-4}$, by assuming that the pockets are parabolic, so we will not distinguish the 2 notions there, and we will talk about pairs.

So, when $c$ is much bigger than $c_0$, the waves are mainly waves of electrons and holes, which push the phonons. What remains in place after the passage of the wave is a heated region where the numbers of electrons and holes have changed, such that the pressure $l$ vanishes, and so nothing pushes the fluid.

Here is the part of the heat carried by the waves in antimony, in logarithmic scale. Since in our computations the anisotropy enters only via the matrix $M$, this part does not depend on the direction:

\begin{center}
\begin{tikzpicture}[xscale=.95,yscale=.8]
\draw[->] (1,-5.6)--(10.5,-5.6) node[right]{\small K};
\draw[->] (1,-5.6)--(1,-1.5) node[above]{\small $a$};
\foreach \x in {2,4,6,8,10} \draw (\x,-5.53)--(\x,-5.67) node[below]{\small \x};
\foreach \y in {-5,-4,-3,-2} \draw (1.06,\y)--(.94,\y) node[left]{\small $10^{\y}$};
\draw[magenta,very thick] plot coordinates {(1.00,-5.3910)(1.25,-5.1600)(1.50,-4.9500)(1.75,-4.7580)(2.00,-4.5820)(2.25,-4.4180)(2.50,-4.2660)(2.75,-4.1240)(3.00,-3.9920)(3.25,-3.8680)(3.50,-3.7520)(3.75,-3.6420)(4.00,-3.5390)(4.25,-3.4400)(4.50,-3.3470)(4.75,-3.2580)(5.00,-3.1740)(5.25,-3.0930)(5.50,-3.0150)(5.75,-2.9410)(6.00,-2.8700)(6.25,-2.8010)(6.50,-2.7350)(6.75,-2.6710)(7.00,-2.6100)(7.25,-2.5510)(7.50,-2.4930)(7.75,-2.4380)(8.00,-2.3840)(8.25,-2.3320)(8.50,-2.2810)(8.75,-2.2320)(9.00,-2.1840)(9.25,-2.1370)(9.50,-2.0920)(9.75,-2.0480)(10.00,-2.0050)};
\fill (8,-2.384) circle(.05 and .06) node[below right]{\small $0.4\%$ at 8 K};
\end{tikzpicture}

\smallskip

{\footnotesize The part of the heat which is carried by the fast waves in antimony.}
\end{center}

The small speed $c_0$ has another interpretation, which does not need any assumption on the recombination. For a heat pulse as above, consider the mean square distance
$$m(t)=\int x^2E(x,t)dx=-\frac{\partial^2E(q,t)}{\partial q^2}\Big|_{q=0}$$
where at time 0 the heat is exactly on the plane. For the phonons of bismuth this was studied in \cite{bis}, by using a formula from \cite{lhl}. In the present case, we have:

\begin{theorem}
Let $\Omega$ be a collision operator with $\Omega\varepsilon=\Omega o=0$, in a compensated metal.
\begin{enumerate}
\item We have $m(t)=2\int_0^t(t-y)\left<e^{-y\Omega_H}A\widehat\varepsilon,A\widehat\varepsilon\,\right>dy$, and $m(t)/t^2$ is decreasing.

\item If the odd functions in the kernel of $\Omega$ are the combinations of $k_1,k_2,k_3$, then $m(t)/t^2\to c_0^2$.

\item If $e$ is a principal axis of $M$, and $k_e$ is an eigenvector of $\Omega$, with eigenvalue $\Gamma>0$, then $m(t)\geq2c_0^2h_\Gamma(t)$, with $h_\Gamma(t)=(\Gamma t-1+e^{-\Gamma t})/\Gamma^2$, and $m(t)/2t$ is increasing, with limit $D\in[c_0^2/\Gamma,\infty]$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We have $\Omega_H\widehat\varepsilon=0$, and by expanding the semigroup in powers of $q$, the coefficient of $q^2$ in $E(q,t)$ is $-\int_0^t(t-y)\left<e^{-y\Omega_H}A\widehat\varepsilon,A\widehat\varepsilon\,\right>dy$, which gives the formula. By taking $y=tz$ we obtain
$$\frac{m(t)}{t^2}=2\int_0^1(1-z)\left<e^{-tz\Omega_H}A\widehat\varepsilon,A\widehat\varepsilon\,\right>dz$$
which is decreasing in $t$, because $\Omega_H$ is positive.

(2) The limit is $||P_0A\widehat\varepsilon||^2$, with $P_0$ being the projection on the kernel of $\Omega_H$, which is the intersection of the kernel of $\Omega$ with $H$. The function $A\widehat\varepsilon$ is odd, so only $k_1,k_2,k_3$ matter. By Proposition 3.2 the projection of $A\widehat\varepsilon$ on their span is $l(\widehat\varepsilon)\kappa$, whose squared norm is $(Ts)^2(M^{-1})_{ee}/(TC)=c_0^2$.

(3) Here $\kappa$ is a multiple of $k_e$, and the component of $A\widehat\varepsilon$ on it, whose squared norm is $c_0^2$, contributes with $2c_0^2\int_0^t(t-y)e^{-\Gamma y}dy$. The rest is orthogonal to an eigenvector of $\Omega_H$, and has a positive contribution. More precisely, with $\mu$ being the spectral measure of $A\widehat\varepsilon$ with respect to $\Omega_H$, we have $m(t)=2\int h_\lambda(t)d\mu(\lambda)$, and $h_\lambda(t)/t$ increases to $1/\lambda$, so $m(t)/2t$ increases to $\int\lambda^{-1}d\mu(\lambda)$.
\end{proof}

Here again no gap is needed, and the recombination, which acts on the even functions $1_a$ only, does not appear at long times. The number $D$ is the diffusivity of the heat, and it is infinite when the small rates are too many. When it is finite, the heat conductivity $CD$ is at least $Cc_0^2/\Gamma$, which gives a lower bound for $\Gamma$.

Finally, for very short times the phonons and the carriers conserve their momenta separately, and we have:

\begin{theorem}
Assume that the kernel of $\Omega$ is spanned by $\varepsilon$, by the functions $1_a$, and by the components of the momentum of the phonons, and of the momentum of the carriers, and that $e$ is a principal axis for both mass matrices. Then there are at most $2$ waves in each direction, with speeds $c_1',c_2'$, which carry parts $a_1,a_2$ of the heat, and we have
$$a_1c_1'^2+a_2c_2'^2=\frac{T}{C}\left(\frac{s_{ph}^2}{M_{ph}}+\frac{s_{el}^2}{M_{el}}\right)\geq c_0^2$$
with $s_{ph},s_{el}$ being the entropies of the phonons and of the carriers.
\end{theorem}

\begin{proof}
The momenta of the phonons and of the carriers are orthogonal, and both are in $H$, the metal being compensated. So, the compression of $A$ to the conserved quantities exchanges the even part $S$ with the span of the 2 momenta, and its kernel in $S$ has codimension at most 2. The nonzero eigenvalues are $\pm c_j'$, and the eigenvectors are $(\zeta_j\pm\zeta_j')/\sqrt2$, with $\zeta_j\in S$ and $\zeta_j'$ in the span of the momenta being unit vectors. As before, $a_j=\left<\widehat\varepsilon,\zeta_j\right>^2$. Thus the sum in the statement is the squared norm of the projection of $A\widehat\varepsilon$ on the span of the 2 momenta, and the formula follows from Proposition 2.1, applied separately to the phonons and to the carriers. The inequality is $(s_{ph}+s_{el})^2\leq(M_{ph}+M_{el})(s_{ph}^2/M_{ph}+s_{el}^2/M_{el})$.
\end{proof}

In antimony the carriers alone would have waves with speed 165 km/s, or 246 km/s along the trigonal axis, by the formulas above. So, the fast waves are slowed down by the phonons, which at 8 K have about $99\%$ of the mass.

\section{Heat pulses at long times}

In order to have the true shape of the pulse, we need the next order after Theorem 5.1. We use the relaxation model, with rate $\gamma$, and we denote by $Q$ the projection on the orthogonal of $K\cap H$ in $H$. Let $S_0$ be the orthogonal of $w$ in $S$. We set
$$G=\frac{||QA\chi_+||^2}{\gamma}\quad,\quad\left<Bs,s'\right>=\frac{\left<QAs,QAs'\right>}{\gamma}$$
where $B$ is an operator on $S_0$. These are the constants for the damping of the waves, and for the diffusion of the rest. We have the following result:

\begin{theorem}
In the relaxation model, in a compensated metal, assume that the heat is deposited at time $0$ with a profile whose Fourier transform is smooth, with compact support, and that there is no set of positive measure where $v_e$ is constant, for the phonons, and for each pocket. Then for $t\to\infty$ we have, uniformly in $x$,
$$E(x,t)=\frac{a}{2}\Big(g_{2Gt}(x-ct)+g_{2Gt}(x+ct)\Big)+\sum_jb_jg_{2D_jt}(x)+O(1/t)$$
where $g_y$ is the Gaussian density of variance $y$, where $D_j>0$ are some of the eigenvalues of $B$, where $b_j>0$ have sum $1-a$, and where $G>0$.
\end{theorem}

\begin{proof}
Let $\varphi$ be the Fourier transform of the profile. We must estimate the integral over $q$ of the difference between the Fourier transforms, and show that it is $O(1/t)$.

{\em Step 1.} Let $|q|\leq\delta$, with $\delta$ small. Here the spectrum of $iqA+\Omega_H$ has a part near 0, which was described after Theorem 4.2, and the rest, which contributes with $O(e^{-\gamma t/2})$. The space $K\cap H$ is the sum of the lines spanned by $\chi_\pm$, and of the space $Z$ spanned by $S_0$, and by the components of the momentum which are orthogonal to $\kappa$. On this space $P_0AP_0=0$, with $P_0$ being the projection on $K\cap H$, so by perturbation theory the generator on the corresponding subspace is $q^2F+O(q^3)$, with
$$\left<Fz,z'\right>=\frac{\left<QAz,QAz'\right>}{\gamma}$$
for $z,z'\in Z$. If $Fz=0$ then $QAz=0$, and since $P_0Az=0$ we have $Az=0$, which implies $z=0$, by Step 2 below, with $\omega=0$. Thus $F$ is strictly positive, and so is $G$, by the same argument, with $\omega=\pm c$. The operator $F$ commutes with $k\to-k$, and it is $B$ on the even functions in $S_0$, which are the only ones that matter, because $\widehat\varepsilon$ is even.

By comparing the semigroups of $q^2F+O(q^3)$ and $q^2F$, the difference is at most a constant times $t|q|^3e^{-\delta'q^2t}$, with $\delta'>0$, and the same holds for the 2 waves. The initial vector $\widehat\varepsilon$ has components $\sqrt{a/2}$ on the 2 waves, and a component $\zeta$ with $||\zeta||^2=1-a$ on $S_0$, and for $q\neq0$ these change by $O(q)$. Thus the difference between the transforms is at most a constant times $(|q|+|q|^3t)e^{-\delta'q^2t}$, and its integral is $O(1/t)$. The numbers $b_j$ are the squared norms of the components of $\zeta$ on the eigenspaces of $B$, when they are not 0.

{\em Step 2.} Let $q\neq0$. We claim that the spectrum of $iqA+\Omega_H$ is contained in $Re(z)>0$. Since the real part of this operator is positive, a point of the spectrum with $Re(z)=0$ is an approximate eigenvalue $z=iq\omega$, so there are unit vectors $\phi_l$ with $(iqA+\Omega_H-iq\omega)\phi_l\to0$. By taking the scalar product with $\phi_l$ we obtain $||\phi_l-P_0\phi_l||\to0$, and since $K\cap H$ is finite dimensional, we can assume that $\phi_l$ converges to a unit vector $\phi\in K\cap H$, with $(A-\omega)\phi=0$. This means that
$$(v_e-\omega)\phi=(\alpha+\beta v_e)o$$
for some numbers $\alpha,\beta$. On the phonons we have $o=0$, so $\phi=0$ there, by our assumption. Since $\phi$ is on the phonons of the form $\alpha'\varepsilon+u\cdot k$, we obtain $\alpha'=0$, by using $k\to-k$, and then $u=0$. Thus $\phi=\sum_a\beta_a1_a$, and on the pocket $a$ we have $(v_e-\omega)\beta_a=\alpha+\beta v_e$, and so $\beta_a=\beta$, because $v_e$ is not constant there, by our assumption. We conclude that $\phi=\beta o$, which is orthogonal to $H$, and so $\phi=0$, contradiction.

{\em Step 3.} The operator $iqA+\Omega_H$ is bounded, and depends continuously on $q$, so by Step 2 there is $\delta''>0$ such that, for $\delta\leq|q|\leq N$, its spectrum is contained in $Re(z)>\delta''$. By integrating the resolvent on a contour we obtain that the semigroup is $O(e^{-\delta''t})$, uniformly for these $q$. By taking $N$ such that $\varphi(q)=0$ for $|q|>N$, this finishes the proof.
\end{proof}

Assume that we have 2 types of pockets, which are exchanged by the symmetries of the crystal which fix $e$, or send it to $-e$, as it happens for the trigonal axis of antimony. The component $\zeta$ in the above proof is a multiple of $\sqrt{1-a}\,\widehat\varepsilon-\sqrt a\,\widehat h$, and by symmetry this is an eigenvector of $B$. Thus there is only 1 pulse staying in place, with some diffusion constant $D$, and we have 3 pulses in total.

We have tested this with the program {\tt kinetic.py}, on a model with isotropic phonons, electrons and holes, with 552 modes. In the units there, with $\gamma=1$, we have $c_0=0.294$ and $c=0.752$, so $a=0.152$, and the damping constants are $G=0.243$ and $D=0.474$. The computed mean square distance agrees with Theorem 5.2, with and without recombination. The biggest difference between the computed pulse, and the 3 Gaussian pulses, for a narrow smooth heater, is $0.051/t$ at $t=50$, and $0.038/t$ at $t=800$, in agreement with the error $O(1/t)$. Here the carriers are not degenerate, and the part of the number of pairs which moves, after a pulse of imbalance, is $0.902$, instead of $1-a=0.848$. Here are the pulses at $t=25$ and $t=100$, with the dots being the 3 Gaussian pulses:

\begin{center}
\begin{tikzpicture}[xscale=.068,yscale=42]
\draw[->] (-97,0)--(101,0) node[right]{\small $x$};
\foreach \x in {-80,-40,0,40,80} \draw (\x,.001)--(\x,-.001) node[below]{\small \x};
\draw[blue,thick] plot coordinates {(-45,0.0000)(-44,0.0000)(-43,0.0000)(-42,0.0000)(-41,0.0000)(-40,0.0000)(-39,0.0000)(-38,0.0000)(-37,0.0000)(-36,0.0000)(-35,0.0000)(-34,0.0000)(-33,0.0000)(-32,0.0000)(-31,0.0000)(-30,0.0001)(-29,0.0002)(-28,0.0004)(-27,0.0008)(-26,0.0014)(-25,0.0024)(-24,0.0038)(-23,0.0053)(-22,0.0068)(-21,0.0079)(-20,0.0084)(-19,0.0083)(-18,0.0076)(-17,0.0066)(-16,0.0055)(-15,0.0046)(-14,0.0041)(-13,0.0041)(-12,0.0049)(-11,0.0065)(-10,0.0092)(-9,0.0131)(-8,0.0182)(-7,0.0247)(-6,0.0323)(-5,0.0407)(-4,0.0492)(-3,0.0571)(-2,0.0635)(-1,0.0677)(0,0.0692)(1,0.0677)(2,0.0635)(3,0.0571)(4,0.0492)(5,0.0407)(6,0.0323)(7,0.0247)(8,0.0182)(9,0.0131)(10,0.0092)(11,0.0065)(12,0.0049)(13,0.0041)(14,0.0041)(15,0.0046)(16,0.0055)(17,0.0066)(18,0.0076)(19,0.0083)(20,0.0084)(21,0.0079)(22,0.0068)(23,0.0053)(24,0.0038)(25,0.0024)(26,0.0014)(27,0.0008)(28,0.0004)(29,0.0002)(30,0.0001)(31,0.0000)(32,0.0000)(33,0.0000)(34,0.0000)(35,0.0000)(36,0.0000)(37,0.0000)(38,0.0000)(39,0.0000)(40,0.0000)(41,0.0000)(42,0.0000)(43,0.0000)(44,0.0000)(45,0.0000)};
\draw[magenta,very thick] plot coordinates {(-95,0.0001)(-94,0.0001)(-93,0.0002)(-92,0.0002)(-91,0.0004)(-90,0.0005)(-89,0.0007)(-88,0.0009)(-87,0.0012)(-86,0.0015)(-85,0.0019)(-84,0.0023)(-83,0.0027)(-82,0.0030)(-81,0.0034)(-80,0.0037)(-79,0.0040)(-78,0.0042)(-77,0.0043)(-76,0.0043)(-75,0.0043)(-74,0.0041)(-73,0.0039)(-72,0.0036)(-71,0.0033)(-70,0.0029)(-69,0.0026)(-68,0.0022)(-67,0.0019)(-66,0.0016)(-65,0.0013)(-64,0.0011)(-63,0.0009)(-62,0.0007)(-61,0.0005)(-60,0.0004)(-59,0.0003)(-58,0.0002)(-57,0.0002)(-56,0.0001)(-55,0.0001)(-54,0.0001)(-53,0.0001)(-52,0.0000)(-51,0.0000)(-50,0.0000)(-49,0.0000)(-48,0.0000)(-47,0.0000)(-46,0.0000)(-45,0.0000)(-44,0.0000)(-43,0.0000)(-42,0.0000)(-41,0.0000)(-40,0.0000)(-39,0.0000)(-38,0.0000)(-37,0.0000)(-36,0.0000)(-35,0.0001)(-34,0.0001)(-33,0.0001)(-32,0.0002)(-31,0.0002)(-30,0.0003)(-29,0.0004)(-28,0.0006)(-27,0.0008)(-26,0.0010)(-25,0.0013)(-24,0.0017)(-23,0.0022)(-22,0.0027)(-21,0.0034)(-20,0.0042)(-19,0.0052)(-18,0.0063)(-17,0.0076)(-16,0.0090)(-15,0.0106)(-14,0.0123)(-13,0.0142)(-12,0.0162)(-11,0.0183)(-10,0.0204)(-9,0.0226)(-8,0.0247)(-7,0.0268)(-6,0.0287)(-5,0.0304)(-4,0.0319)(-3,0.0331)(-2,0.0340)(-1,0.0345)(0,0.0347)(1,0.0345)(2,0.0340)(3,0.0331)(4,0.0319)(5,0.0304)(6,0.0287)(7,0.0268)(8,0.0247)(9,0.0226)(10,0.0204)(11,0.0183)(12,0.0162)(13,0.0142)(14,0.0123)(15,0.0106)(16,0.0090)(17,0.0076)(18,0.0063)(19,0.0052)(20,0.0042)(21,0.0034)(22,0.0027)(23,0.0022)(24,0.0017)(25,0.0013)(26,0.0010)(27,0.0008)(28,0.0006)(29,0.0004)(30,0.0003)(31,0.0002)(32,0.0002)(33,0.0001)(34,0.0001)(35,0.0001)(36,0.0000)(37,0.0000)(38,0.0000)(39,0.0000)(40,0.0000)(41,0.0000)(42,0.0000)(43,0.0000)(44,0.0000)(45,0.0000)(46,0.0000)(47,0.0000)(48,0.0000)(49,0.0000)(50,0.0000)(51,0.0000)(52,0.0000)(53,0.0001)(54,0.0001)(55,0.0001)(56,0.0001)(57,0.0002)(58,0.0002)(59,0.0003)(60,0.0004)(61,0.0005)(62,0.0007)(63,0.0009)(64,0.0011)(65,0.0013)(66,0.0016)(67,0.0019)(68,0.0022)(69,0.0026)(70,0.0029)(71,0.0033)(72,0.0036)(73,0.0039)(74,0.0041)(75,0.0043)(76,0.0043)(77,0.0043)(78,0.0042)(79,0.0040)(80,0.0037)(81,0.0034)(82,0.0030)(83,0.0027)(84,0.0023)(85,0.0019)(86,0.0015)(87,0.0012)(88,0.0009)(89,0.0007)(90,0.0005)(91,0.0004)(92,0.0002)(93,0.0002)(94,0.0001)(95,0.0001)};
\foreach \x/\y in {-85/0.0017,-80/0.0034,-75/0.0043,-70/0.0033,-65/0.0015,-25/0.0014,-20/0.0044,-15/0.0108,-10/0.0205,-5/0.0302,0/0.0344,5/0.0302,10/0.0205,15/0.0108,20/0.0044,25/0.0014,65/0.0015,70/0.0033,75/0.0043,80/0.0034,85/0.0017} \fill (\x,\y) circle(.55 and .00095);
\foreach \x/\y in {-25/0.0021,-20/0.0077,-15/0.0057,-10/0.0101,-5/0.0410,0/0.0667,5/0.0410,10/0.0101,15/0.0057,20/0.0077,25/0.0021} \fill (\x,\y) circle(.55 and .00095);
\node[blue] at (14,.064){\small $t=25$};
\node[magenta] at (26,.022){\small $t=100$};
\end{tikzpicture}

\smallskip

{\footnotesize A heat pulse in a fluid of phonons, electrons and holes, in the relaxation model, with $a=0.152$.}
\end{center}

For antimony the 2 moving pulses are much smaller and faster than here.

\section{Impurities, isotopes and recombination}

In a true crystal there are also collisions which are not conservative. The impurities take the momentum of the electrons and holes, and the isotopes take the momentum of the phonons. Also, the electrons can pass from one type of pocket to the other one, and this is the recombination. Let us assume that these processes are slow. So, we write the collision operator as $\Omega=\Omega_0+\delta R$, with $\Omega_0$ being conservative, with no assumption on its rates, with $R$ being a bounded positive operator, satisfying $R\varepsilon=Ro=0$, and with $\delta>0$ being small. We assume that we have 2 types of pockets, and that $k_e$ is an eigenvector of $M$, and we use the unit vectors $\widehat\varepsilon,\widehat h$, and $\widehat k=k_e/||k_e||$. Finally, we assume that the slow collisions do not mix these 3 quantities with the other conserved ones. In other words, with $P_0$ being the projection on $K\cap H$, we assume that we have
$$P_0R\widehat k=\Gamma\widehat k\quad,\quad P_0R\widehat h=r\widehat h$$
with $\Gamma,r\geq0$ being the rates for the loss of momentum, and for the relaxation of the numbers of carriers. This assumption holds for antimony, when $R$ has the symmetries of the crystal. Indeed, $\widehat\varepsilon,\widehat h$ are the only functions in $S$ having these symmetries, and the momentum along the trigonal axis, or orthogonal to it, can only be mixed with the odd combinations of the functions $1_a$. These come from the pockets of holes which are exchanged by $k\to-k$, but these pockets being connected, their differences relax quickly, and we can forget about them. We are interested in the evolution at long times, of order $1/\delta$, and at long distances, of the same order, and we have:

\begin{theorem}
When $\delta\to0$, for the time $t/\delta$ and the wave number $\delta q$, the heat of a heat pulse converges to the first component of the solution of the system
$$\frac{dE}{dt}=-iqc_0U\quad,\quad\frac{dU}{dt}=-iqc_0E-iqc_1N-\Gamma U\quad,\quad\frac{dN}{dt}=-iqc_1U-rN$$
with $E=1,U=0,N=0$ at time $0$, uniformly for $t$ bounded.
\end{theorem}

\begin{proof}
The generator is $\Omega_{0,H}+\delta Y$, with $Y=P_H(R+iqA)P_H$, and time is multiplied by $1/\delta$. Thus we can use Theorem 4.1, with $N=1/\delta$, and the limit is $e^{-tP_0YP_0}$, with $P_0$ being the projection on $K\cap H$. The vectors $\widehat\varepsilon,\widehat h,\widehat k$ span an invariant subspace for $P_0RP_0$, by assumption, and because $R\widehat\varepsilon=0$, and for $P_0AP_0$ too, by Proposition 3.2. In this basis $A$ has the matrix elements $\left<A\widehat\varepsilon,\widehat k\right>=c_0$ and $\left<A\widehat h,\widehat k\right>=c_1$, for a suitable sign of $h$, and $R$ is diagonal, with entries $0,r,\Gamma$.
\end{proof}

Here $U$ is the velocity of the fluid, multiplied by $\sqrt M$, up to the normalization of $E$, and $N$ is the imbalance. The program {\tt kinetic.py} checks the convergence, with the difference being 0.276, 0.104, 0.037 for $\delta=0.1,0.03,0.01$. The loss $\Gamma$ is an average of the losses, with the weights given by the masses. If the carriers lose their momentum with rate $\Gamma_{el}$, and the phonons with rate $\Gamma_{ph}$, we have
$$\Gamma=\frac{M_{el}\Gamma_{el}+M_{ph}\Gamma_{ph}}{M_{el}+M_{ph}}$$
and so the impurities seen by the electrons become less important when the temperature increases. Also, if the compensation is not perfect, we must add to $\Gamma$ the number in Theorem 3.3, when this is small.

By eliminating $U,N$ we obtain the equation that we will study in the next 2 sections:

\begin{proposition}
The Laplace transform of the heat is
$$E(q,p)=\frac{(p+\Gamma)(p+r)+q^2c_1^2}{p(p+\Gamma)(p+r)+q^2(c^2p+c_0^2r)}$$
and the modes $e^{pt}$ are given by the equation $p(p+\Gamma)(p+r)+q^2(c^2p+c_0^2r)=0$.
\end{proposition}

\begin{proof}
From the last equation of the system we have $N=-iqc_1U/(p+r)$. By using this in the second equation we obtain $U=-iqc_0E/(p+\Gamma+q^2c_1^2/(p+r))$, and then the first equation, which is $pE-1=-iqc_0U$, gives the result, by using $c_0^2+c_1^2=c^2$.
\end{proof}

Without losses, for $p$ much bigger than $r$ the equation is $p^2+q^2c^2=0$, and for $p$ much smaller than $r$ it is $p^2+q^2c_0^2=0$. This is the passage between the 2 speeds of Olejnik \cite{ole}.

\section{Exact pulses with recombination}

We go back now to the variable $x$. We will prove that the heat is always positive, in a setting which covers both the above system, and the one in section 10. Consider finitely many real variables, which are of 2 kinds, even and odd, as the energies and numbers of particles, and the momenta, and consider matrices of the form
$$R=\begin{pmatrix}R_+&0\\0&R_-\end{pmatrix}\quad,\quad A=\begin{pmatrix}0&uv^t\\vu^t&0\end{pmatrix}$$
with $R_+,R_-\geq0$ being symmetric. Here $R$ contains the collisions, and $A$ the transport, and the point is that the transport couples only one combination $u$ of the even variables, with one combination $v$ of the odd ones. We measure an even unit vector $z$, which is conserved, $R_+z=0$:

\begin{theorem}
In the above setting, assume $\left<u,z\right>\neq0$, and consider the numbers
$$c=||u||\cdot||v||\quad,\quad a=\frac{\left<u,z\right>^2}{||u||^2}\quad,\quad\lambda=\frac{1}{2}\left(\frac{\left<R_+u,u\right>}{||u||^2}+\frac{\left<R_-v,v\right>}{||v||^2}\right)$$
Then for $t>0$ the function $\left<e^{-t(R+iqA)}z,z\right>$ is the Fourier transform of a probability measure on $[-ct,ct]$, which is of the following form, with $\varrho\geq0$:
$$\frac{a}{2}\,e^{-\lambda t}\big(\delta_{ct}+\delta_{-ct}\big)+P(D\geq t)\delta_0+\varrho(x,t)dx$$
Here $D\in[0,\infty]$ is a random variable, which is $0$ with probability $a$, and which has Laplace transform $\mathbb E(e^{-pD})=\left<u,z\right>^2/(p\left<(p+R_+)^{-1}u,u\right>)$.
\end{theorem}

\begin{proof}
{\em Step 1.} Consider the functions $U(p)=\left<(p+R_+)^{-1}u,u\right>$ and $V(p)=\left<(p+R_-)^{-1}v,v\right>$. By eliminating the odd variables, the Laplace transform of our function is the matrix element of $(p+R_++q^2V(p)uu^t)^{-1}$ on $z$, and since $(p+R_+)^{-1}z=z/p$ we obtain
$$\frac{1}{p}-\frac{q^2V(p)\left<u,z\right>^2}{p^2(1+q^2U(p)V(p))}=\frac{1-F(p)}{p}+\frac{F(p)}{p}\cdot\frac{\xi(p)^2}{q^2+\xi(p)^2}$$
with $F(p)=\left<u,z\right>^2/(pU(p))$ and $\xi(p)=1/\sqrt{U(p)V(p)}$.

{\em Step 2.} Let $p=|p|e^{i\alpha}$, with $0<\alpha<\pi$. By diagonalizing $R_+,R_-$, both $U(p)$ and $V(p)$ are sums of positive multiples of numbers $1/(p+y)$, with $y\geq0$, so their arguments are in $[-\alpha,0]$. It follows that the arguments of $F(p)$ and of $\xi(p)/p$ are in $[-\alpha,0]$ too. Thus both $F(p)$ and $\xi(p)/p$ are Stieltjes functions \cite{ssv}, meaning that they are of the form
$$b+\frac{b'}{p}+\int_0^\infty\frac{d\nu(y)}{p+y}$$
with $b,b'\geq0$, and with $\nu$ being a positive measure on $(0,\infty)$. For $F$ we have $b=a$, by taking $p\to\infty$, and $b'=0$, because for $p\to0$ we have $F(0)=\left<u,z\right>^2/||P_+u||^2\leq1$, with $P_+$ being the projection on the kernel of $R_+$, which contains $z$. So $F$ is the Laplace transform of a random variable $D\in[0,\infty]$, which is 0 with probability $a$, which has a density on $(0,\infty)$, and which is $\infty$ with probability $1-F(0)$.

{\em Step 3.} For $\psi(p)=c\,\xi(p)/p$ we have $b'=0$, because $\xi(p)\to0$ for $p\to0$, and $\psi(p)=1+\lambda/p+O(1/p^2)$ for $p\to\infty$, by expanding $U(p)$ and $V(p)$. So $b=1$, and $\nu$ has mass $\lambda$. Since $p/(p+y)=\int_0^\infty(1-e^{-ps})ye^{-ys}ds$, we have
$$p\psi(p)=p+\int_0^\infty(1-e^{-ps})j(s)ds\quad,\quad j(s)=\int_0^\infty ye^{-ys}d\nu(y)$$
with $j$ having mass $\lambda$. Thus $\mathbb E(e^{-pS_x})=e^{-xp\psi(p)}$, where $S_x=x+J_1+\ldots+J_n$, with $n$ being a Poisson variable of parameter $\lambda x$, and with the jumps $J_i>0$ being independent, with density $j/\lambda$. Let $L_t$ be the inverse of this process, that is, the biggest $x$ with $S_x\leq t$. Since $P(L_t\geq x)=P(S_x\leq t)$, the Laplace transform in $t$ of the density of $L_t$ is $\psi(p)e^{-xp\psi(p)}$.

{\em Step 4.} Now let $X_t=\pm cL_{t-D}$, with $D$ independent of the process, and with a random sign, and with $X_t=0$ for $t\leq D$. The density of $X_t$ at $x\neq0$ has Laplace transform
$$F(p)\cdot\frac{\psi(p)}{2c}\,e^{-|x|p\psi(p)/c}=\frac{F(p)}{p}\cdot\frac{\xi(p)}{2}\,e^{-|x|\xi(p)}$$
and the mass at 0, which is $P(D\geq t)$, has Laplace transform $(1-F(p))/p$. By Step 1 this is exactly our function. We have $|X_t|\leq ct$, with equality when $D=0$ and when there is no jump before the time $t$, and this has probability $ae^{-\lambda t}$. In the other cases $L_{t-D}$ has a density. Indeed, either we are inside a jump, and $L_{t-D}$ is the position of this jump, which has a density, or we are not, and $L_{t-D}$ is $t$ minus a sum of independent variables, including at least one jump, or $D>0$, which have densities.
\end{proof}

So, our particle of heat waits for a time $D$, and then it moves in one of the 2 directions, with speed $c$, but with stops, whose durations are the jumps $J_i$. Of course, only the law at each time is determined by our system, and this is one way of realizing it. Here is now what we obtain for the heat in a metal, with $E(x,t)$ being the solution from section 7:

\begin{theorem}
Assume $0<a<1$, $r>0$ and $\Gamma\geq0$. For any $t>0$, the heat $E(x,t)$ given by the system in Theorem $7.1$ is a probability measure, supported on $[-ct,ct]$, equal to
$$\frac{a}{2}\,e^{-\lambda t}\big(\delta_{ct}+\delta_{-ct}\big)+(1-a)e^{-art}\delta_0+\varrho(x,t)dx$$
with $a=c_0^2/c^2$ and $\lambda=(\Gamma+(1-a)r)/2$, and with $\varrho\geq0$.
\end{theorem}

\begin{proof}
We use Theorem 8.1 with the even variables $E,N$, and with the odd variable $U$. We have $u=(c_0,c_1)$ and $v=1$, and $R_+$ is diagonal, with entries $0,r$, and $R_-=\Gamma$. Thus $||u||=c$, the numbers $a$ and $\lambda$ are those in the statement, and we have
$$\mathbb E(e^{-pD})=\frac{c_0^2}{c_0^2+c_1^2p/(p+r)}=\frac{a(p+r)}{p+ar}=a+(1-a)\frac{ar}{p+ar}$$
so $D$ is 0 with probability $a$, and is exponential of parameter $ar$ with probability $1-a$.
\end{proof}

The singular parts of this measure are those found by Rukolaine \cite{ruk}, for the equations of ballistic heat conduction. In our realization the mean time before the heat moves is $(1-a)/(ar)$, because for each recombination, which lasts for a time $1/r$, only a part $a$ of the heat leaves with the wave. For several types of pockets, with rates $r_i$ and coefficients $c_i$, the same proof works, with $c_1^2p/(p+r)$ replaced by $\sum_ic_i^2p/(p+r_i)$. Regarding now the long times, we have:

\begin{theorem}
Let $X_t$ be a random variable whose law is $E(x,t)$. It has variance $2c_0^2h_\Gamma(t)$, with $h_\Gamma(t)=(\Gamma t-1+e^{-\Gamma t})/\Gamma^2$, and $h_0(t)=t^2/2$, and for $t\to\infty$ the following happen:
\begin{enumerate}
\item If $\Gamma>0$, then $X_t/\sqrt t$ converges in law to the Gaussian of variance $2c_0^2/\Gamma$.

\item If $\Gamma=0$, then $X_t/t$ converges in law to $\pm c_0$, with probability $1/2$ each, and the $2$ corresponding pulses have variance $c_1^2t/r$, asymptotically.
\end{enumerate}
\end{theorem}

\begin{proof}
The first assertion follows from Theorem 5.2, or from the coefficient of $q^2$ in Proposition 7.2, which is $-c_0^2/(p^2(p+\Gamma))$.

(1) For $q=y/\sqrt t$ with $y$ fixed, the equation in Proposition 7.2 has a root $p=-q^2c_0^2/\Gamma+O(q^4)$, whose coefficient converges to 1, and the other 2 roots are close to $-\Gamma,-r$, and have together an exponentially small contribution, even when $\Gamma=r$. Thus the Fourier transform converges to $e^{-y^2c_0^2/\Gamma}$.

(2) For small $q$ the equation has 2 roots $p=\pm iqc_0+\alpha q^2+O(q^3)$, where by identifying the terms of order 3 we have $2r\alpha+c^2-c_0^2=0$, so $\alpha=-c_1^2/(2r)$. The corresponding coefficients converge to $1/2$, and the third root does not contribute at the limit.
\end{proof}

So, without losses, the heat leaves the heater slowly, and at the end it travels with the small speed $c_0$. Here are the 3 stages, in units where $c=r=1$, for $a=0.2$ and $\Gamma=0$, with a narrow heater, and with only the side $x>0$ being represented:

\begin{center}
\begin{tikzpicture}[xscale=.27,yscale=.9]
\draw[->] (0,0)--(47,0) node[right]{\small $x$};
\draw[->] (0,0)--(0,3.3);
\foreach \x in {10,20,30,40} \draw (\x,.05)--(\x,-.05) node[below]{\small \x};
\begin{scope}
\clip (-.1,-.01) rectangle (46,3.2);
\draw[brown,thick,yscale=25] plot coordinates {(0.30,0.1590)(0.35,0.1150)(0.40,0.0917)(0.45,0.0810)(0.50,0.0769)(0.55,0.0757)(0.60,0.0756)(0.65,0.0758)(0.70,0.0762)(0.75,0.0766)(0.80,0.0770)(0.85,0.0774)(0.90,0.0777)(0.95,0.0780)(1.00,0.0783)(1.05,0.0786)(1.10,0.0788)(1.15,0.0791)(1.20,0.0793)(1.25,0.0794)(1.30,0.0796)(1.35,0.0797)(1.40,0.0798)(1.45,0.0799)(1.50,0.0800)(1.55,0.0801)(1.60,0.0801)(1.65,0.0801)(1.70,0.0800)(1.75,0.0800)(1.80,0.0799)(1.85,0.0798)(1.90,0.0797)(1.95,0.0796)(2.00,0.0794)(2.05,0.0792)(2.10,0.0790)(2.15,0.0788)(2.20,0.0785)(2.25,0.0782)(2.30,0.0779)(2.35,0.0776)(2.40,0.0773)(2.45,0.0769)(2.50,0.0765)(2.55,0.0761)(2.60,0.0757)(2.65,0.0752)(2.70,0.0747)(2.75,0.0743)(2.80,0.0737)(2.85,0.0732)(2.90,0.0727)(2.95,0.0721)(3.00,0.0715)(3.05,0.0709)(3.10,0.0703)(3.15,0.0696)(3.20,0.0690)(3.25,0.0683)(3.30,0.0676)(3.35,0.0669)(3.40,0.0662)(3.45,0.0654)(3.50,0.0647)(3.55,0.0639)(3.60,0.0632)(3.65,0.0624)(3.70,0.0616)(3.75,0.0607)(3.80,0.0599)(3.85,0.0591)(3.90,0.0582)(3.95,0.0574)(4.00,0.0565)(4.05,0.0556)(4.10,0.0547)(4.15,0.0538)(4.20,0.0529)(4.25,0.0520)(4.30,0.0511)(4.35,0.0501)(4.40,0.0492)(4.45,0.0483)(4.50,0.0473)(4.55,0.0464)(4.60,0.0455)(4.65,0.0445)(4.70,0.0435)(4.75,0.0426)(4.80,0.0416)(4.85,0.0407)(4.90,0.0397)(4.95,0.0388)(5.00,0.0378)(5.05,0.0369)(5.10,0.0359)(5.15,0.0350)(5.20,0.0340)(5.25,0.0331)(5.30,0.0321)(5.35,0.0312)(5.40,0.0303)(5.45,0.0294)(5.50,0.0285)(5.55,0.0277)(5.60,0.0272)(5.65,0.0271)(5.70,0.0276)(5.75,0.0291)(5.80,0.0313)(5.85,0.0339)(5.90,0.0361)(5.95,0.0367)(6.00,0.0349)(6.05,0.0307)(6.10,0.0247)(6.15,0.0180)(6.20,0.0118)(6.25,0.0070)(6.30,0.0037)(6.35,0.0018)(6.40,0.0008)(6.45,0.0003)(6.50,0.0001)(6.55,0.0000)(6.60,0.0000)(6.65,0.0000)(6.70,0.0000)(6.75,0.0000)(6.80,0.0000)(6.85,0.0000)(6.90,0.0000)(6.95,0.0000)(7.00,0.0000)(7.05,0.0000)(7.10,0.0000)(7.15,0.0000)(7.20,0.0000)(7.25,0.0000)(7.30,0.0000)(7.35,0.0000)(7.40,0.0000)(7.45,0.0000)(7.50,0.0000)(7.55,0.0000)(7.60,0.0000)(7.65,0.0000)(7.70,0.0000)(7.75,0.0000)(7.80,0.0000)(7.85,0.0000)(7.90,0.0000)(7.95,0.0000)(8.00,0.0000)};
\draw[blue,thick,yscale=25] plot coordinates {(0.00,0.0464)(0.25,0.0177)(0.50,0.0093)(0.75,0.0104)(1.00,0.0117)(1.25,0.0131)(1.50,0.0145)(1.75,0.0161)(2.00,0.0177)(2.25,0.0193)(2.50,0.0210)(2.75,0.0227)(3.00,0.0244)(3.25,0.0262)(3.50,0.0280)(3.75,0.0298)(4.00,0.0315)(4.25,0.0332)(4.50,0.0349)(4.75,0.0365)(5.00,0.0381)(5.25,0.0396)(5.50,0.0410)(5.75,0.0423)(6.00,0.0435)(6.25,0.0446)(6.50,0.0455)(6.75,0.0463)(7.00,0.0470)(7.25,0.0475)(7.50,0.0479)(7.75,0.0481)(8.00,0.0482)(8.25,0.0481)(8.50,0.0478)(8.75,0.0474)(9.00,0.0469)(9.25,0.0462)(9.50,0.0453)(9.75,0.0444)(10.00,0.0433)(10.25,0.0421)(10.50,0.0407)(10.75,0.0393)(11.00,0.0378)(11.25,0.0363)(11.50,0.0346)(11.75,0.0330)(12.00,0.0312)(12.25,0.0295)(12.50,0.0278)(12.75,0.0260)(13.00,0.0243)(13.25,0.0225)(13.50,0.0209)(13.75,0.0192)(14.00,0.0176)(14.25,0.0161)(14.50,0.0146)(14.75,0.0132)(15.00,0.0118)(15.25,0.0105)(15.50,0.0094)(15.75,0.0083)(16.00,0.0072)(16.25,0.0063)(16.50,0.0054)(16.75,0.0047)(17.00,0.0039)(17.25,0.0033)(17.50,0.0028)(17.75,0.0023)(18.00,0.0018)(18.25,0.0015)(18.50,0.0012)(18.75,0.0009)(19.00,0.0007)(19.25,0.0005)(19.50,0.0004)(19.75,0.0003)(20.00,0.0002)(20.25,0.0000)(20.50,0.0000)(20.75,0.0000)(21.00,0.0000)(21.25,0.0000)(21.50,0.0000)(21.75,0.0000)(22.00,0.0000)(22.25,0.0000)(22.50,0.0000)(22.75,0.0000)(23.00,0.0000)(23.25,0.0000)(23.50,0.0000)(23.75,0.0000)(24.00,0.0000)(24.25,0.0000)(24.50,0.0000)(24.75,0.0000)(25.00,0.0000)(25.25,0.0000)(25.50,0.0000)(25.75,0.0000)(26.00,0.0000)(26.25,0.0000)(26.50,0.0000)(26.75,0.0000)(27.00,0.0000)(27.25,0.0000)(27.50,0.0000)(27.75,0.0000)(28.00,0.0000)(28.25,0.0000)(28.50,0.0000)(28.75,0.0000)(29.00,0.0000)(29.25,0.0000)(29.50,0.0000)(29.75,0.0000)(30.00,0.0000)(30.25,0.0000)(30.50,0.0000)(30.75,0.0000)(31.00,0.0000)(31.25,0.0000)(31.50,0.0000)(31.75,0.0000)(32.00,0.0000)(32.25,0.0000)(32.50,0.0000)(32.75,0.0000)(33.00,0.0000)(33.25,0.0000)(33.50,0.0000)(33.75,0.0000)(34.00,0.0000)(34.25,0.0000)(34.50,0.0000)(34.75,0.0000)(35.00,0.0000)(35.25,0.0000)(35.50,0.0000)(35.75,0.0000)(36.00,0.0000)(36.25,0.0000)(36.50,0.0000)(36.75,0.0000)(37.00,0.0000)(37.25,0.0000)(37.50,0.0000)(37.75,0.0000)(38.00,0.0000)(38.25,0.0000)(38.50,0.0000)(38.75,0.0000)(39.00,0.0000)(39.25,0.0000)(39.50,0.0000)(39.75,0.0000)(40.00,0.0000)(40.25,0.0000)(40.50,0.0000)(40.75,0.0000)(41.00,0.0000)(41.25,0.0000)(41.50,0.0000)(41.75,0.0000)(42.00,0.0000)(42.25,0.0000)(42.50,0.0000)(42.75,0.0000)(43.00,0.0000)(43.25,0.0000)(43.50,0.0000)(43.75,0.0000)(44.00,0.0000)(44.25,0.0000)(44.50,0.0000)(44.75,0.0000)(45.00,0.0000)(45.25,0.0000)(45.50,0.0000)(45.75,0.0000)(46.00,0.0000)};
\draw[magenta,very thick,yscale=25] plot coordinates {(0.00,0.0000)(0.25,0.0000)(0.50,0.0000)(0.75,0.0000)(1.00,0.0000)(1.25,0.0000)(1.50,0.0000)(1.75,0.0000)(2.00,0.0000)(2.25,0.0000)(2.50,0.0000)(2.75,0.0000)(3.00,0.0001)(3.25,0.0001)(3.50,0.0001)(3.75,0.0001)(4.00,0.0001)(4.25,0.0001)(4.50,0.0001)(4.75,0.0002)(5.00,0.0002)(5.25,0.0002)(5.50,0.0003)(5.75,0.0003)(6.00,0.0003)(6.25,0.0004)(6.50,0.0004)(6.75,0.0005)(7.00,0.0006)(7.25,0.0006)(7.50,0.0007)(7.75,0.0008)(8.00,0.0009)(8.25,0.0010)(8.50,0.0011)(8.75,0.0012)(9.00,0.0013)(9.25,0.0015)(9.50,0.0016)(9.75,0.0018)(10.00,0.0020)(10.25,0.0021)(10.50,0.0023)(10.75,0.0026)(11.00,0.0028)(11.25,0.0030)(11.50,0.0033)(11.75,0.0035)(12.00,0.0038)(12.25,0.0041)(12.50,0.0044)(12.75,0.0048)(13.00,0.0051)(13.25,0.0055)(13.50,0.0059)(13.75,0.0063)(14.00,0.0067)(14.25,0.0071)(14.50,0.0076)(14.75,0.0080)(15.00,0.0085)(15.25,0.0090)(15.50,0.0095)(15.75,0.0100)(16.00,0.0106)(16.25,0.0111)(16.50,0.0117)(16.75,0.0123)(17.00,0.0128)(17.25,0.0134)(17.50,0.0140)(17.75,0.0146)(18.00,0.0152)(18.25,0.0159)(18.50,0.0165)(18.75,0.0171)(19.00,0.0177)(19.25,0.0183)(19.50,0.0189)(19.75,0.0195)(20.00,0.0201)(20.25,0.0207)(20.50,0.0213)(20.75,0.0219)(21.00,0.0224)(21.25,0.0230)(21.50,0.0235)(21.75,0.0240)(22.00,0.0245)(22.25,0.0250)(22.50,0.0254)(22.75,0.0258)(23.00,0.0262)(23.25,0.0266)(23.50,0.0269)(23.75,0.0272)(24.00,0.0275)(24.25,0.0277)(24.50,0.0279)(24.75,0.0281)(25.00,0.0282)(25.25,0.0284)(25.50,0.0284)(25.75,0.0285)(26.00,0.0285)(26.25,0.0284)(26.50,0.0284)(26.75,0.0283)(27.00,0.0281)(27.25,0.0280)(27.50,0.0278)(27.75,0.0275)(28.00,0.0273)(28.25,0.0270)(28.50,0.0267)(28.75,0.0263)(29.00,0.0259)(29.25,0.0255)(29.50,0.0251)(29.75,0.0246)(30.00,0.0242)(30.25,0.0237)(30.50,0.0231)(30.75,0.0226)(31.00,0.0221)(31.25,0.0215)(31.50,0.0209)(31.75,0.0203)(32.00,0.0197)(32.25,0.0191)(32.50,0.0185)(32.75,0.0179)(33.00,0.0173)(33.25,0.0167)(33.50,0.0161)(33.75,0.0155)(34.00,0.0148)(34.25,0.0142)(34.50,0.0136)(34.75,0.0131)(35.00,0.0125)(35.25,0.0119)(35.50,0.0113)(35.75,0.0108)(36.00,0.0102)(36.25,0.0097)(36.50,0.0092)(36.75,0.0087)(37.00,0.0082)(37.25,0.0078)(37.50,0.0073)(37.75,0.0069)(38.00,0.0065)(38.25,0.0061)(38.50,0.0057)(38.75,0.0053)(39.00,0.0050)(39.25,0.0046)(39.50,0.0043)(39.75,0.0040)(40.00,0.0037)(40.25,0.0034)(40.50,0.0032)(40.75,0.0029)(41.00,0.0027)(41.25,0.0025)(41.50,0.0023)(41.75,0.0021)(42.00,0.0019)(42.25,0.0017)(42.50,0.0016)(42.75,0.0014)(43.00,0.0013)(43.25,0.0012)(43.50,0.0011)(43.75,0.0010)(44.00,0.0009)(44.25,0.0008)(44.50,0.0007)(44.75,0.0006)(45.00,0.0006)(45.25,0.0005)(45.50,0.0004)(45.75,0.0004)(46.00,0.0004)};
\end{scope}
\node[brown] at (5.5,2.4){\small $t=6$};
\node[blue] at (14.5,1.2){\small $t=20$};
\node[magenta] at (34,.95){\small $t=60$};
\end{tikzpicture}

\smallskip

{\footnotesize A heat pulse with recombination. The small fast wave is the peak at $x=6$, and the slow wave is at $x=27$.}
\end{center}

The program {\tt pulses.py} checks these formulas, for 40 random choices of the constants.

\section{The windows of the waves}

When the momentum is lost, or when the carriers recombine, for certain wavelengths there are no waves, the 3 roots of the equation in Proposition 7.2 being all real. We say that there are waves of wave number $q>0$ when 2 of the roots are not real, and we call windows the intervals formed by such numbers $q$. We have:

\begin{theorem}
Assume $0<a<1$, $r>0$ and $\Gamma>0$, let $g=\Gamma/r$, and consider the numbers
$$a_*(g)=\frac{(1+g)^3}{9(1-g+g^2)}$$
\begin{enumerate}
\item There are waves for all big $q$, and for small $q$ there are waves only when $\Gamma=r$.

\item If $a$ is strictly between $g$ and $a_*(g)$, there are $2$ windows, $(q_1,q_2)$ and $(q_3,\infty)$.

\item If $a$ is outside the closed interval between $g$ and $a_*(g)$, there is $1$ window $(q_1,\infty)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We can assume $r=c=1$, and we set $y=q^2$. We need the sign of the discriminant $\Delta(y)$ of the polynomial $p(p+g)(p+1)+y(p+a)$, which is strictly negative when there are waves. The computation gives
$$\Delta(y)=-4y^3+(1-10g+g^2+18a(1+g)-27a^2)y^2$$
$$\qquad\qquad+\,2\big(g(1-4g+g^2)-a(1+g)(2-5g+2g^2)\big)y+g^2(1-g)^2$$
and (1) follows by looking at the first and the last term, for $g\neq1$. This is a polynomial of degree 3 in $y$, whose own discriminant has a surprisingly simple form, namely:
$$16a(1-a)(a-g)\Big((1+g)^3-9a(1-g+g^2)\Big)^3$$

If this number is strictly negative, which happens in the situation of (3), then $\Delta$ has only 1 real root, which is simple. If $g\neq1$ the product of the 3 roots is $g^2(1-g)^2/4>0$, so this real root is strictly positive, and we have 1 window. If $g=1$ we have $\Delta(0)=0$ and $\Delta'(0)=-4(1-a)<0$, so the real root is 0, and $q_1=0$.

If the number is strictly positive, as in (2), then $\Delta$ has 3 distinct real roots, and we must show that they are strictly positive for $g\neq1$, with the smallest one being 0 for $g=1$. We have
$$a_*(g)-g=\frac{(1-2g)^3}{9(1-g+g^2)}$$
so the pairs $(g,a)$ in (2) form 2 connected regions, one with $g<1/2$, and the other one with $g>1/2$. In each of them the roots depend continuously on $(g,a)$, and can change their sign only when $\Delta(0)=0$, which means $g=1$. Near $g=1$ the smallest root is close to $g^2(1-g)^2/(4(1-a))$, so it does not change its sign there either. Thus it is enough to look at one pair in each region. For $a=1/10$ and $g=1/100$ we have $\Delta(0)>0$, $\Delta(1/100)<0$, $\Delta(61/200)>0$, and $\Delta(1)<0$, and for $a=19/20$ and $g=11/10$ we have the same signs at $0,1/10,33/100,1$. Thus the roots are as claimed, and the sign of $\Delta$ gives the 2 windows.
\end{proof}

The 2 regions in (2) touch at the point $a=g=1/2$. Here they are, colored:

\begin{center}
\begin{tikzpicture}[xscale=4.4,yscale=4]
\fill[magenta!35] plot coordinates {(0.50,0.5000)(0.48,0.4800)(0.46,0.4601)(0.44,0.4403)(0.42,0.4206)(0.40,0.4012)(0.38,0.3820)(0.36,0.3632)(0.34,0.3447)(0.32,0.3266)(0.30,0.3090)(0.28,0.2919)(0.26,0.2752)(0.24,0.2591)(0.22,0.2436)(0.20,0.2286)(0.18,0.2142)(0.16,0.2004)(0.14,0.1871)(0.12,0.1745)(0.10,0.1625)(0.08,0.1511)(0.06,0.1402)(0.04,0.1300)(0.02,0.1203)(0.00,0.1111)} -- (0,0) -- cycle;
\fill[blue!25] plot coordinates {(0.50,0.5000)(0.52,0.5200)(0.54,0.5399)(0.56,0.5597)(0.58,0.5794)(0.60,0.5988)(0.62,0.6180)(0.64,0.6368)(0.66,0.6553)(0.68,0.6734)(0.70,0.6910)(0.72,0.7081)(0.74,0.7248)(0.76,0.7409)(0.78,0.7564)(0.80,0.7714)(0.82,0.7858)(0.84,0.7996)(0.86,0.8129)(0.88,0.8255)(0.90,0.8375)(0.92,0.8489)(0.94,0.8598)(0.96,0.8700)(0.98,0.8797)(1.00,0.8889)(1.02,0.8975)(1.04,0.9056)(1.06,0.9132)(1.08,0.9204)(1.10,0.9270)(1.12,0.9333)(1.14,0.9391)(1.16,0.9445)(1.18,0.9495)(1.20,0.9541)(1.22,0.9584)(1.24,0.9624)(1.26,0.9661)(1.28,0.9695)(1.30,0.9726)(1.32,0.9754)(1.34,0.9781)(1.36,0.9804)(1.38,0.9826)(1.40,0.9846)(1.42,0.9864)(1.44,0.9881)(1.46,0.9895)(1.48,0.9909)(1.50,0.9921)(1.52,0.9931)(1.54,0.9941)(1.56,0.9949)(1.58,0.9957)(1.60,0.9964)(1.62,0.9970)(1.64,0.9975)(1.66,0.9979)(1.68,0.9983)(1.70,0.9986)(1.72,0.9989)(1.74,0.9991)(1.76,0.9993)(1.78,0.9995)(1.80,0.9996)(1.82,0.9997)(1.84,0.9998)(1.86,0.9999)(1.88,0.9999)(1.90,1.0000)(1.92,1.0000)(1.94,1.0000)(1.96,1.0000)(1.98,1.0000)(2.00,1.0000)} -- (1,1) -- (.5,.5) -- cycle;
\draw[->] (0,0)--(2.15,0) node[right]{\small $g=\Gamma/r$};
\draw[->] (0,0)--(0,1.12) node[above]{\small $a$};
\foreach \x/\l in {.5/0.5,1/1,1.5/1.5,2/2} \draw (\x,.012)--(\x,-.012) node[below]{\small \l};
\foreach \y/\l in {.111/{1/9},.5/0.5,1/1} \draw (.012,\y)--(-.012,\y) node[left]{\small \l};
\draw[dashed] (0,1)--(2,1);
\draw[blue,thick] (0,0)--(1,1);
\draw[magenta,very thick] plot coordinates {(0.00,0.1110)(0.03,0.1270)(0.07,0.1440)(0.10,0.1630)(0.13,0.1830)(0.17,0.2050)(0.20,0.2290)(0.23,0.2540)(0.27,0.2810)(0.30,0.3090)(0.33,0.3390)(0.37,0.3690)(0.40,0.4010)(0.43,0.4340)(0.47,0.4670)(0.50,0.5000)(0.53,0.5330)(0.57,0.5660)(0.60,0.5990)(0.63,0.6310)(0.67,0.6610)(0.70,0.6910)(0.73,0.7190)(0.77,0.7460)(0.80,0.7710)(0.83,0.7950)(0.87,0.8170)(0.90,0.8370)(0.93,0.8560)(0.97,0.8730)(1.00,0.8890)(1.03,0.9030)(1.07,0.9160)(1.10,0.9270)(1.13,0.9370)(1.17,0.9460)(1.20,0.9540)(1.23,0.9610)(1.27,0.9670)(1.30,0.9730)(1.33,0.9770)(1.37,0.9810)(1.40,0.9850)(1.43,0.9880)(1.47,0.9900)(1.50,0.9920)(1.53,0.9940)(1.57,0.9950)(1.60,0.9960)(1.63,0.9970)(1.67,0.9980)(1.70,0.9990)(1.73,0.9990)(1.77,0.9990)(1.80,1.0000)(1.83,1.0000)(1.87,1.0000)(1.90,1.0000)(1.93,1.0000)(1.97,1.0000)(2.00,1.0000)};
\node[magenta] at (1.5,.83){\small $a=a_*(g)$};
\node[blue] at (.64,.76){\small $a=g$};
\node at (1.25,.3){\small 1 window};
\node at (.25,.55){\small 1 window};
\end{tikzpicture}

\smallskip

{\footnotesize The region with 2 windows. For a metal where $a$ is small, this is the small corner near 0.}
\end{center}

On the curves which separate the regions, the polynomial $\Delta$ has a double root, and everything can be computed:

\begin{proposition}
On the boundary of the above regions, with $y=c^2q^2/r^2$, the following happen:
\begin{enumerate}
\item If $a=g$, there are waves precisely for $y>1/4$.

\item If $a=a_*(g)$, there are waves precisely for $y>y_1$, except for $y=y_0$, where $y_0=(1-g+g^2)/3$ and $y_1=9g^2(1-g)^2/(4(1-g+g^2)^2)$. At $y=y_0$ the $3$ roots are equal.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Here $p(p+g)(p+1)+y(p+g)$ is a multiple of $p+g$, and $\Delta(y)=(1-4y)(y-g(1-g))^2$, which is strictly negative precisely for $y>1/4$, because $g(1-g)\leq1/4$.

(2) Here we have $\Delta(y)=-4(y-y_0)^2(y-y_1)$, and the difference
$$y_0-y_1=\frac{(g+1)^2(g-2)^2(2g-1)^2}{12(1-g+g^2)^2}$$
is positive. For $y=y_0$ the polynomial is $(p+(1+g)/3)^3$.
\end{proof}

For the losses being very small, the windows can be computed explicitly, and this gives a better understanding of what the 2 windows are:

\begin{proposition}
For $a<1/9$ and $\Gamma\to0$, the first window starts at $q_1\simeq\Gamma/(2c_0)$, and $q_2,q_3$ converge to
$$q_\pm^2=\frac{r^2}{8c^2}\left(1+18a-27a^2\pm\sqrt{(1-a)(1-9a)^3}\right)$$
and for small $a$ these are $q_2\simeq2c_0r/c^2$ and $q_3\simeq r/(2c)$.
\end{proposition}

\begin{proof}
For $g=0$ the polynomial in the proof of Theorem 9.1 is $-4y^3+(1+18a-27a^2)y^2-4ay$, and its nonzero roots are those in the statement, because $(1+18a-27a^2)^2-64a=(1-a)(1-9a)^3$. For small $g$ the third root is close to $0$, and satisfies $g^2-4ay\simeq0$, so $y\simeq g^2/(4a)$, and in the original units this is $\Gamma^2/(4c_0^2)$. For small $a$ the roots are close to $4a$ and $1/4$.
\end{proof}

Thus the first window consists of slow waves, with speed about $c_0$, whose period is long with respect to the recombination, and the second one consists of fast waves, with speed about $c$, whose period is short with respect to it. Between them the waves are killed by the recombination. Here is the speed $|Im(p)|/q$ of the waves, for $a=0.06$ and $g=0.01$, in units where $c=r=1$, as a function of the wave number $q$:

\begin{center}
\begin{tikzpicture}[xscale=3,yscale=2.3]
\draw[->] (-2.6,0)--(.95,0) node[right]{\small $q$};
\draw[->] (-2.6,0)--(-2.6,1.2);
\foreach \x/\l in {-2/0.01,-1/0.1,0/1} \draw (\x,.03)--(\x,-.03) node[below]{\small \l};
\draw[dashed] (-2.6,1)--(.8,1); \draw[dashed] (-2.6,.245)--(.8,.245);
\node[left] at (-2.6,1){\small $c$}; \node[left] at (-2.6,.245){\small $c_0$};
\draw[magenta,very thick] plot coordinates {(-2.60,0.0000)(-2.57,0.0000)(-2.54,0.0000)(-2.51,0.0000)(-2.48,0.0000)(-2.45,0.0000)(-2.42,0.0000)(-2.39,0.0000)(-2.36,0.0000)(-2.33,0.0000)(-2.30,0.0000)(-2.27,0.0000)(-2.24,0.0000)(-2.21,0.0000)(-2.18,0.0000)(-2.15,0.0000)(-2.12,0.0000)(-2.08,0.0000)(-2.06,0.0000)(-2.02,0.0000)(-1.99,0.0000)(-1.96,0.0000)(-1.93,0.0000)(-1.90,0.0000)(-1.87,0.0000)(-1.84,0.0000)(-1.81,0.0000)(-1.78,0.0000)(-1.75,0.0000)(-1.72,0.0000)(-1.69,0.0000)(-1.66,0.0510)(-1.63,0.0970)(-1.60,0.1240)(-1.57,0.1430)(-1.54,0.1580)(-1.51,0.1700)(-1.48,0.1800)(-1.45,0.1880)(-1.42,0.1940)(-1.39,0.2000)(-1.36,0.2050)(-1.33,0.2090)(-1.30,0.2120)(-1.27,0.2150)(-1.24,0.2170)(-1.21,0.2190)(-1.18,0.2210)(-1.15,0.2220)(-1.12,0.2240)(-1.09,0.2240)(-1.06,0.2250)(-1.03,0.2260)(-0.99,0.2260)(-0.96,0.2260)(-0.94,0.2260)(-0.91,0.2260)(-0.87,0.2250)(-0.84,0.2240)(-0.81,0.2230)(-0.78,0.2220)(-0.75,0.2210)(-0.72,0.2190)(-0.69,0.2170)(-0.66,0.2140)(-0.63,0.2110)(-0.60,0.2070)(-0.57,0.2010)(-0.54,0.1950)(-0.51,0.1870)(-0.48,0.1770)(-0.45,0.1630)(-0.42,0.1430)(-0.39,0.1110)(-0.36,0.0360)(-0.33,0.0000)(-0.30,0.0000)(-0.27,0.1940)(-0.24,0.4080)(-0.21,0.5270)(-0.18,0.6110)(-0.15,0.6750)(-0.12,0.7260)(-0.09,0.7680)(-0.06,0.8020)(-0.03,0.8310)(0.00,0.8550)(0.03,0.8750)(0.06,0.8920)(0.09,0.9070)(0.12,0.9200)(0.15,0.9310)(0.18,0.9400)(0.22,0.9480)(0.25,0.9550)(0.28,0.9610)(0.31,0.9660)(0.34,0.9710)(0.37,0.9750)(0.40,0.9780)(0.43,0.9810)(0.46,0.9830)(0.49,0.9850)(0.52,0.9870)(0.55,0.9890)(0.58,0.9900)(0.61,0.9920)(0.64,0.9930)(0.67,0.9940)(0.70,0.9950)};
\end{tikzpicture}

\smallskip

{\footnotesize The slow waves and the fast waves, separated by a region where there are no waves.}
\end{center}

The program {\tt windows.py} checks Theorem 9.1 on 200000 random pairs $(g,a)$, by computing the roots. There are 191661 pairs with 1 window, and 8339 pairs with 2 windows, without exceptions.

We should mention that a wave means here an exponent $p$ which is not real, and that it can be strongly damped. For a slow pulse to be seen in a crystal of length $L$, we need in addition $\Gamma L/c_0$ to be small, because the pulse arrives at the time $L/c_0$, and it is damped by $e^{-\Gamma t/2}$, and we need $c_1^2/(rc_0L)$ to be small, because this is the variance of the pulse, divided by $L^2$, by Theorem 8.3. For the fast fronts, we need $(\Gamma+(1-a)r)L/(2c)$ to be small, by Theorem 8.2. In conclusion, regarding the existence of the slow second sound, as a separate phenomenon, we have:

\begin{theorem}
For $a<1/9$ there are slow waves, separated from the fast ones by an interval without waves, if and only if $\Gamma<ar$.
\end{theorem}

\begin{proof}
The function $a_*$ is increasing on $[0,2]$, because its derivative has the sign of $(2-g)^2$, and we have $a_*(0)=1/9$. So, for $a<1/9$ we have $a<a_*(g)$ for any $g\in[0,2]$, and also for $g>2$, where $a_*(g)>1$, because $(1+g)^3-9(1-g+g^2)=(g-2)^3$. For $\Gamma>0$ the result follows then from Theorem 9.1, and from Proposition 9.2 (1) in the case $a=g$, and for $\Gamma=0$ it follows from the proof of Proposition 9.3.
\end{proof}

\section{Electrons dragging the phonons}

In the previous sections the phonons, the electrons and the holes move with the same velocity. This is correct if they exchange their momentum quickly. However, the phonons are heavy, so this exchange needs some time, and we discuss now what happens when its rate is finite. We assume that $e$ is a principal axis for the mass matrices of the phonons and of the carriers, with eigenvalues $M_{ph},M_{el}$, and we set $M=M_{ph}+M_{el}$. We denote by $\theta_{ph}$ the rate at which the phonons lose their momentum to the carriers, when these are at rest, and by $\theta_{el}$ the rate at which the carriers lose their momentum to the phonons. The conservation of the total momentum gives
$$M_{ph}\theta_{ph}=M_{el}\theta_{el}$$
In other words, when the phonons and the carriers have velocities $u_{ph},u_{el}$ in the direction $e$, there is a friction force $M_{ph}\theta_{ph}(u_{el}-u_{ph})$ acting on the phonons, and the opposite force acts on the carriers. We set $\theta_*=\theta_{ph}+\theta_{el}$, which is the rate of relaxation for the relative velocity $u_{el}-u_{ph}$. We first have the following result, about the heat, which uses the numbers in Theorem 5.3:

\begin{theorem}
Assume that the collisions are those in Theorem $5.3$, plus slow collisions, which exchange the momenta of the phonons and of the carriers with rates $\delta\theta_{ph},\delta\theta_{el}$, and which exchange their energies, with $\delta\to0$. Then the mean square distance $m_\delta$ of a heat pulse satisfies
$$\delta^2m_\delta(t/\delta)\to c_0^2t^2+2(c_*^2-c_0^2)\cdot\frac{\theta_*t-1+e^{-\theta_*t}}{\theta_*^2}\quad,\quad c_*^2=\frac{T}{C}\left(\frac{s_{ph}^2}{M_{ph}}+\frac{s_{el}^2}{M_{el}}\right)$$
and so, at this scale, the heat spreads with speed $c_*$ at short times, and with speed $c_0$ at long times.
\end{theorem}

\begin{proof}
We use the formula in Theorem 5.2 (1), where the semigroup acts on the odd function $A\widehat\varepsilon$. Here the operators are self-adjoint, and $\Omega_H/\delta$ increases to infinity outside the kernel, so for $y>0$ the semigroup converges strongly to $e^{-yP_0RP_0}P_0$, with $P_0$ being the projection on the conserved quantities of the fast collisions, and with $R$ being the slow collisions. On the span of the 2 momenta, $P_0RP_0$ acts as $0$ on the total momentum, and as $\theta_*$ on its orthogonal, and the exchange of energy, which acts on even functions, does not appear. The squared norm of $P_0A\widehat\varepsilon$ is $c_*^2$, by Theorem 5.3, and the one of its component on the total momentum is $c_0^2$. By dominated convergence, the limit is $2\int_0^t(t-y)(c_0^2+(c_*^2-c_0^2)e^{-\theta_*y})dy$, which gives the result.
\end{proof}

Thus, the exchange of momentum matters for the heat only at times of order $1/\theta_*$, and we have $c_*\geq c_0$, with equality when the entropies are proportional to the masses. Regarding now the waves, we have seen that these are mainly made of pairs of electrons and holes. So, let us neglect the entropy of the carriers, and the small part of the heat which goes with the waves. In terms of the number $N$ of pairs, and of the velocities $U_{el},U_{ph}$, normalized as before, the system, without losses, is
$$\frac{dN}{dt}=-iqc_{el}U_{el}\quad,\quad\frac{dU_{el}}{dt}=-iqc_{el}N-\theta_{el}U_{el}+\sqrt{\theta_{el}\theta_{ph}}\,U_{ph}$$
$$\frac{dU_{ph}}{dt}=-\theta_{ph}U_{ph}+\sqrt{\theta_{el}\theta_{ph}}\,U_{el}$$
where $c_{el}$ is the speed of the waves for the carriers alone. By Theorem 4.2 the speed of the waves for the whole fluid is $c=c_{el}\sqrt{M_{el}/M}$. We have here a surprise, because the equation of the modes is the same as the one for the recombination, without losses, so we can use the computations from section 9:

\begin{theorem}
The modes $e^{pt}$ of the above system are given by the equation
$$p^2(p+\theta_*)+q^2(c_{el}^2p+c^2\theta_*)=0$$
and regarding the waves, we have the following $2$ situations:
\begin{enumerate}
\item If $M_{ph}\leq8M_{el}$ there are waves for any $q>0$, except for $q=\theta_*/(\sqrt3\,c_{el})$, in the case of equality.

\item If $M_{ph}>8M_{el}$ there are waves precisely for $q<q_-$ and for $q>q_+$, where
$$q_\pm^2=\frac{\theta_*^2}{8c_{el}^2}\left(1+18b-27b^2\pm\sqrt{(1-b)(1-9b)^3}\right)\quad,\quad b=\frac{M_{el}}{M}$$
and for $b$ small we have $q_-\simeq2\theta_{ph}/c$ and $q_+\simeq\theta_{el}/(2c_{el})$.
\end{enumerate}
\end{theorem}

\begin{proof}
From the third equation $U_{ph}=\sqrt{\theta_{el}\theta_{ph}}\,U_{el}/(p+\theta_{ph})$, and by using this in the second one, the coefficient of $U_{el}$ becomes
$$p+\theta_{el}-\frac{\theta_{el}\theta_{ph}}{p+\theta_{ph}}=\frac{p(p+\theta_*)}{p+\theta_{ph}}$$
so the modes are given by $p^2(p+\theta_*)+q^2c_{el}^2(p+\theta_{ph})=0$. Since $\theta_{ph}=b\theta_*$ and $c^2=bc_{el}^2$, this is the equation in the statement. In units where $\theta_*=c_{el}=1$, this is the equation in section 9, with $r=1$ and $\Gamma=0$, and with $a=b$. The discriminant there, for $g=0$, is
$$\Delta(y)=-y\big(4y^2-(1+18b-27b^2)y+4b\big)$$
and the discriminant of the second factor is $(1-b)(1-9b)^3$. For $b>1/9$ this is strictly negative, so $\Delta(y)<0$ for any $y>0$, and there are waves for any $q$. For $b=1/9$ there is a double root, at $y=1/3$. For $b<1/9$ there are 2 roots, which are positive, and we obtain (2). The condition $b<1/9$ means $M_{ph}>8M_{el}$. Finally, for $b$ small we have $q_-\simeq2\sqrt b\theta_*/c_{el}$, which is $2\theta_{ph}/c$, and $q_+\simeq\theta_*/(2c_{el})$.
\end{proof}

Thus, when the phonons are more than 8 times heavier than the carriers, the waves of the carriers alone, and the waves of the whole fluid, are separated by a region where there are no waves at all. Otherwise we can pass continuously from one to the other. For gases which are partially ionized, the same equation and the same critical ratio are in \cite{scb}, with the ions dragging the neutral atoms, and for a gas dragging dust the critical ratio, in the form of a proportion of $8/9$ of dust, is in \cite{dcl}. Now let us look at the pulses. Here again we obtain a positive measure:

\begin{theorem}
Consider a pulse creating at time $0$ pairs of electrons and holes, on the plane $x=0$. At any time $t>0$ the density of pairs given by the above system is a probability measure, equal to
$$\frac{1}{2}\,e^{-\theta_{el}t/2}(\delta_{c_{el}t}+\delta_{-c_{el}t})+\varrho(x,t)dx$$
with $\varrho\geq0$ being supported on $[-c_{el}t,c_{el}t]$. At long times there are $2$ pulses, moving with speeds $\pm c$, and having variance $(c_{el}^2-c^2)t/\theta_*$, asymptotically.
\end{theorem}

\begin{proof}
We use Theorem 8.1, with the even variable $N$, and with the odd variables $U_{el},U_{ph}$. We have $u=c_{el}$, and $v$ is the first vector of the basis, and $R_+=0$, so $a=1$, $D=0$, and $\lambda=\theta_{el}/2$. At long times we use the equation of the modes, which is the one in Theorem 8.3 (2), and the variance there is, in the present notations, $(c_{el}^2-c^2)t/\theta_*$.
\end{proof}

This measure is well known in the theory of viscoelasticity, where our equations are those of a Zener material \cite{bba}. Here is a picture, in units where $c_{el}=\theta_*=1$, for phonons which are 24 times heavier than the carriers, so that $c=0.2$, and with only the side $x>0$ being represented:

\begin{center}
\begin{tikzpicture}[xscale=.125,yscale=22]
\draw[->] (0,0)--(101,0) node[right]{\small $x$};
\draw[->] (0,0)--(0,.145);
\foreach \x in {20,40,60,80,100} \draw (\x,.002)--(\x,-.002) node[below]{\small \x};
\draw[brown,thick] plot coordinates {(0.00,0.0701)(0.05,0.0702)(0.10,0.0704)(0.15,0.0708)(0.20,0.0713)(0.25,0.0718)(0.30,0.0724)(0.35,0.0729)(0.40,0.0735)(0.45,0.0741)(0.50,0.0746)(0.55,0.0751)(0.60,0.0756)(0.65,0.0761)(0.70,0.0766)(0.75,0.0771)(0.80,0.0775)(0.85,0.0779)(0.90,0.0783)(0.95,0.0787)(1.00,0.0791)(1.05,0.0795)(1.10,0.0798)(1.15,0.0801)(1.20,0.0804)(1.25,0.0807)(1.30,0.0810)(1.35,0.0812)(1.40,0.0814)(1.45,0.0817)(1.50,0.0819)(1.55,0.0820)(1.60,0.0822)(1.65,0.0823)(1.70,0.0825)(1.75,0.0826)(1.80,0.0827)(1.85,0.0827)(1.90,0.0828)(1.95,0.0828)(2.00,0.0828)(2.05,0.0828)(2.10,0.0828)(2.15,0.0828)(2.20,0.0827)(2.25,0.0827)(2.30,0.0826)(2.35,0.0825)(2.40,0.0824)(2.45,0.0823)(2.50,0.0821)(2.55,0.0820)(2.60,0.0818)(2.65,0.0816)(2.70,0.0814)(2.75,0.0811)(2.80,0.0809)(2.85,0.0806)(2.90,0.0804)(2.95,0.0801)(3.00,0.0798)(3.05,0.0795)(3.10,0.0792)(3.15,0.0788)(3.20,0.0785)(3.25,0.0781)(3.30,0.0777)(3.35,0.0773)(3.40,0.0769)(3.45,0.0765)(3.50,0.0760)(3.55,0.0756)(3.60,0.0751)(3.65,0.0747)(3.70,0.0742)(3.75,0.0737)(3.80,0.0732)(3.85,0.0727)(3.90,0.0721)(3.95,0.0716)(4.00,0.0711)(4.05,0.0705)(4.10,0.0699)(4.15,0.0694)(4.20,0.0688)(4.25,0.0682)(4.30,0.0676)(4.35,0.0670)(4.40,0.0663)(4.45,0.0657)(4.50,0.0651)(4.55,0.0644)(4.60,0.0638)(4.65,0.0631)(4.70,0.0625)(4.75,0.0618)(4.80,0.0611)(4.85,0.0604)(4.90,0.0597)(4.95,0.0591)(5.00,0.0584)(5.05,0.0577)(5.10,0.0569)(5.15,0.0562)(5.20,0.0555)(5.25,0.0548)(5.30,0.0541)(5.35,0.0534)(5.40,0.0526)(5.45,0.0519)(5.50,0.0512)(5.55,0.0504)(5.60,0.0497)(5.65,0.0490)(5.70,0.0482)(5.75,0.0475)(5.80,0.0467)(5.85,0.0460)(5.90,0.0453)(5.95,0.0445)(6.00,0.0438)(6.05,0.0430)(6.10,0.0423)(6.15,0.0416)(6.20,0.0408)(6.25,0.0401)(6.30,0.0394)(6.35,0.0386)(6.40,0.0379)(6.45,0.0372)(6.50,0.0364)(6.55,0.0357)(6.60,0.0350)(6.65,0.0343)(6.70,0.0336)(6.75,0.0328)(6.80,0.0321)(6.85,0.0314)(6.90,0.0307)(6.95,0.0300)(7.00,0.0294)(7.05,0.0287)(7.10,0.0280)(7.15,0.0273)(7.20,0.0266)(7.25,0.0260)(7.30,0.0253)(7.35,0.0247)(7.40,0.0240)(7.45,0.0234)(7.50,0.0228)(7.55,0.0224)(7.60,0.0222)(7.65,0.0226)(7.70,0.0238)(7.75,0.0260)(7.80,0.0294)(7.85,0.0333)(7.90,0.0368)(7.95,0.0386)(8.00,0.0376)(8.05,0.0337)(8.10,0.0274)(8.15,0.0201)(8.20,0.0133)(8.25,0.0080)(8.30,0.0043)(8.35,0.0020)(8.40,0.0009)(8.45,0.0003)(8.50,0.0001)(8.55,0.0000)(8.60,0.0000)(8.65,0.0000)(8.70,0.0000)(8.75,0.0000)(8.80,0.0000)(8.85,0.0000)(8.90,0.0000)(8.95,0.0000)(9.00,0.0000)};
\draw[blue,thick] plot coordinates {(0.00,0.0092)(0.24,0.0098)(0.49,0.0107)(0.73,0.0117)(0.98,0.0127)(1.22,0.0137)(1.47,0.0147)(1.71,0.0157)(1.96,0.0167)(2.20,0.0177)(2.44,0.0187)(2.69,0.0197)(2.93,0.0207)(3.18,0.0217)(3.42,0.0226)(3.67,0.0235)(3.91,0.0244)(4.16,0.0253)(4.40,0.0261)(4.64,0.0269)(4.89,0.0277)(5.13,0.0284)(5.38,0.0291)(5.62,0.0297)(5.87,0.0303)(6.11,0.0309)(6.36,0.0314)(6.60,0.0318)(6.84,0.0322)(7.09,0.0326)(7.33,0.0329)(7.58,0.0332)(7.82,0.0334)(8.07,0.0335)(8.31,0.0336)(8.56,0.0337)(8.80,0.0337)(9.04,0.0337)(9.29,0.0336)(9.53,0.0335)(9.78,0.0333)(10.02,0.0331)(10.27,0.0328)(10.51,0.0325)(10.76,0.0322)(11.00,0.0318)(11.24,0.0314)(11.49,0.0309)(11.73,0.0304)(11.98,0.0299)(12.22,0.0294)(12.47,0.0288)(12.71,0.0282)(12.96,0.0276)(13.20,0.0270)(13.44,0.0263)(13.69,0.0257)(13.93,0.0250)(14.18,0.0243)(14.42,0.0236)(14.67,0.0229)(14.91,0.0222)(15.16,0.0215)(15.40,0.0207)(15.64,0.0200)(15.89,0.0193)(16.13,0.0186)(16.38,0.0179)(16.62,0.0172)(16.87,0.0165)(17.11,0.0158)(17.36,0.0151)(17.60,0.0144)(17.84,0.0138)(18.09,0.0132)(18.33,0.0125)(18.58,0.0119)(18.82,0.0113)(19.07,0.0108)(19.31,0.0102)(19.56,0.0096)(19.80,0.0091)(20.04,0.0086)(20.29,0.0081)(20.53,0.0076)(20.78,0.0072)(21.02,0.0068)(21.27,0.0063)(21.51,0.0059)(21.76,0.0056)(22.00,0.0052)(22.24,0.0048)(22.49,0.0045)(22.73,0.0042)(22.98,0.0039)(23.22,0.0036)(23.47,0.0034)(23.71,0.0031)(23.96,0.0029)(24.20,0.0026)(24.44,0.0024)(24.69,0.0022)(24.93,0.0021)(25.18,0.0019)(25.42,0.0017)(25.67,0.0016)(25.91,0.0014)(26.16,0.0013)(26.40,0.0012)(26.64,0.0011)(26.89,0.0010)(27.13,0.0009)(27.38,0.0008)(27.62,0.0007)(27.87,0.0006)(28.11,0.0006)(28.36,0.0005)(28.60,0.0005)(28.84,0.0004)(29.09,0.0004)(29.33,0.0003)(29.58,0.0003)(29.82,0.0003)(30.07,0.0002)(30.31,0.0002)(30.56,0.0002)(30.80,0.0002)(31.04,0.0001)(31.29,0.0001)(31.53,0.0001)(31.78,0.0001)(32.02,0.0001)(32.27,0.0001)(32.51,0.0001)(32.76,0.0000)(33.00,0.0000)(33.24,0.0000)(33.49,0.0000)(33.73,0.0000)(33.98,0.0000)(34.22,0.0000)(34.47,0.0000)(34.71,0.0000)(34.96,0.0000)(35.20,0.0000)(35.44,0.0000)(35.69,0.0000)(35.93,0.0000)(36.18,0.0000)(36.42,0.0000)(36.67,0.0000)(36.91,0.0000)(37.16,0.0000)(37.40,0.0000)(37.64,0.0000)(37.89,0.0000)(38.13,0.0000)(38.38,0.0000)(38.62,0.0000)(38.87,0.0000)(39.11,0.0000)(39.36,0.0000)(39.60,0.0000)(39.84,0.0000)(40.09,0.0000)(40.33,0.0000)(40.58,0.0000)(40.82,0.0000)(41.07,0.0000)(41.31,0.0000)(41.56,0.0000)(41.80,0.0000)(42.04,0.0000)(42.29,0.0000)(42.53,0.0000)(42.78,0.0000)(43.02,0.0000)(43.27,0.0000)(43.51,0.0000)(43.76,0.0000)(44.00,0.0000)};
\draw[magenta,very thick] plot coordinates {(0.00,0.0000)(0.56,0.0000)(1.11,0.0000)(1.67,0.0000)(2.22,0.0000)(2.78,0.0000)(3.33,0.0000)(3.89,0.0000)(4.44,0.0000)(5.00,0.0000)(5.56,0.0000)(6.11,0.0000)(6.67,0.0000)(7.22,0.0000)(7.78,0.0000)(8.33,0.0000)(8.89,0.0000)(9.44,0.0000)(10.00,0.0000)(10.56,0.0000)(11.11,0.0000)(11.67,0.0000)(12.22,0.0000)(12.78,0.0001)(13.33,0.0001)(13.89,0.0001)(14.44,0.0001)(15.00,0.0001)(15.56,0.0001)(16.11,0.0001)(16.67,0.0002)(17.22,0.0002)(17.78,0.0002)(18.33,0.0002)(18.89,0.0003)(19.44,0.0003)(20.00,0.0003)(20.56,0.0004)(21.11,0.0004)(21.67,0.0005)(22.22,0.0005)(22.78,0.0006)(23.33,0.0006)(23.89,0.0007)(24.44,0.0008)(25.00,0.0008)(25.56,0.0009)(26.11,0.0010)(26.67,0.0011)(27.22,0.0012)(27.78,0.0013)(28.33,0.0014)(28.89,0.0015)(29.44,0.0016)(30.00,0.0018)(30.56,0.0019)(31.11,0.0021)(31.67,0.0022)(32.22,0.0024)(32.78,0.0025)(33.33,0.0027)(33.89,0.0029)(34.44,0.0031)(35.00,0.0032)(35.56,0.0034)(36.11,0.0036)(36.67,0.0039)(37.22,0.0041)(37.78,0.0043)(38.33,0.0045)(38.89,0.0047)(39.44,0.0050)(40.00,0.0052)(40.56,0.0055)(41.11,0.0057)(41.67,0.0059)(42.22,0.0062)(42.78,0.0064)(43.33,0.0067)(43.89,0.0069)(44.44,0.0072)(45.00,0.0074)(45.56,0.0077)(46.11,0.0079)(46.67,0.0082)(47.22,0.0084)(47.78,0.0087)(48.33,0.0089)(48.89,0.0091)(49.44,0.0093)(50.00,0.0096)(50.56,0.0098)(51.11,0.0100)(51.67,0.0102)(52.22,0.0103)(52.78,0.0105)(53.33,0.0107)(53.89,0.0108)(54.44,0.0110)(55.00,0.0111)(55.56,0.0112)(56.11,0.0114)(56.67,0.0115)(57.22,0.0115)(57.78,0.0116)(58.33,0.0117)(58.89,0.0117)(59.44,0.0118)(60.00,0.0118)(60.56,0.0118)(61.11,0.0118)(61.67,0.0118)(62.22,0.0118)(62.78,0.0117)(63.33,0.0117)(63.89,0.0116)(64.44,0.0116)(65.00,0.0115)(65.56,0.0114)(66.11,0.0113)(66.67,0.0112)(67.22,0.0110)(67.78,0.0109)(68.33,0.0108)(68.89,0.0106)(69.44,0.0105)(70.00,0.0103)(70.56,0.0101)(71.11,0.0099)(71.67,0.0097)(72.22,0.0095)(72.78,0.0093)(73.33,0.0091)(73.89,0.0089)(74.44,0.0087)(75.00,0.0085)(75.56,0.0083)(76.11,0.0081)(76.67,0.0079)(77.22,0.0076)(77.78,0.0074)(78.33,0.0072)(78.89,0.0070)(79.44,0.0067)(80.00,0.0065)(80.56,0.0063)(81.11,0.0061)(81.67,0.0059)(82.22,0.0057)(82.78,0.0054)(83.33,0.0052)(83.89,0.0050)(84.44,0.0048)(85.00,0.0046)(85.56,0.0044)(86.11,0.0043)(86.67,0.0041)(87.22,0.0039)(87.78,0.0037)(88.33,0.0035)(88.89,0.0034)(89.44,0.0032)(90.00,0.0031)(90.56,0.0029)(91.11,0.0028)(91.67,0.0026)(92.22,0.0025)(92.78,0.0024)(93.33,0.0022)(93.89,0.0021)(94.44,0.0020)(95.00,0.0019)(95.56,0.0018)(96.11,0.0017)(96.67,0.0016)(97.22,0.0015)(97.78,0.0014)(98.33,0.0013)(98.89,0.0012)(99.44,0.0012)(100.00,0.0011)};
\node[brown] at (13.5,.1){\small $t=8$};
\node[blue] at (22,.05){\small $t=40$};
\node[magenta] at (72,.03){\small $t=300$};
\end{tikzpicture}

\smallskip

{\footnotesize Pairs of electrons and holes, which start alone, and then drag the phonons.}
\end{center}

We see that in between the wave of the carriers, and the wave of the whole fluid, the pairs just diffuse. Let us add now the losses, with the carriers and the phonons losing their momentum with rates $\Gamma_{el}$ and $\Gamma_{ph}$. It is remarkable that the results in sections 8--9 cover this case too:

\begin{theorem}
With losses $\Gamma_{el},\Gamma_{ph}\geq0$, not both $0$, let $\lambda_-<\lambda_+$ be the eigenvalues of the matrix
$$\begin{pmatrix}\theta_{el}+\Gamma_{el}&-\sqrt{\theta_{el}\theta_{ph}}\\-\sqrt{\theta_{el}\theta_{ph}}&\theta_{ph}+\Gamma_{ph}\end{pmatrix}$$
and set $g=\lambda_-/\lambda_+$ and $a=(\theta_{ph}+\Gamma_{ph})/\lambda_+$. Then $g<a<1$, and the following happen:
\begin{enumerate}
\item There are $2$ windows of waves when $a<a_*(g)$, and only $1$ window when $a>a_*(g)$.

\item The density of pairs created by a pulse is a probability measure, with $2$ fronts moving with speeds $\pm c_{el}$, having mass $\frac{1}{2}\,e^{-(\theta_{el}+\Gamma_{el})t/2}$ each.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The second diagonal entry $\theta_{ph}+\Gamma_{ph}$ is strictly between the eigenvalues, because the other entries are not 0, and this gives $g<a<1$. By eliminating $U_{ph}$, and then $U_{el}$, as in the proof of Theorem 10.2, the modes are given by
$$p(p+\lambda_-)(p+\lambda_+)+q^2c_{el}^2(p+\theta_{ph}+\Gamma_{ph})=0$$
which is the equation in section 9, with $c=c_{el}$, $r=\lambda_+$, $\Gamma=\lambda_-$, and with the above value of $a$. So, we can use Theorem 9.1.

(2) This follows from Theorem 8.1, as in the proof of Theorem 10.3.
\end{proof}

When the losses are small, $\lambda_-$ is close to the average loss $\Gamma$ from section 7. In practice, when $M_{ph}$ is much bigger than $M_{el}$, for seeing the waves of the whole fluid as narrow pulses, in a crystal of length $L$, we need $c/(\theta_{ph}L)$ to be small, this being the variance of the pulse at the time $L/c$, divided by $L^2$, and we need $\Gamma L/(2c)$ to be small, because of the damping. So, without recombination, we need
$$\frac{c}{\theta_{ph}}<<L<<\frac{2c}{\Gamma}$$
and this is possible only when $\Gamma<<\theta_{ph}$, meaning that the fluid loses its momentum more slowly than the phonons give theirs to the electrons and holes.

All the pulses that we met so far are positive, by Theorem 8.1. Let us go back now to the full system, with the variables $E,N,U_{el},U_{ph}$, where the heat is not neglected. Here we have 2 couplings, because the matrix $C$ of the transport, from the even to the odd variables, has rank 2, and the positivity can fail:

\begin{theorem}
For the system with variables $E,N,U_{el},U_{ph}$, with the transport given by
$$C=\frac{1}{\sqrt{10}}\begin{pmatrix}3&4\\5&0\end{pmatrix}$$
and with $\theta_{el}=1$, $\theta_{ph}=9$, without losses, a heat pulse satisfies $\int_t^{2t}E(x,t)dx<0$, for small $t>0$.
\end{theorem}

\begin{proof}
The transport matrix has eigenvalues $\pm2,\pm1$, with eigenvectors $(V_j,\pm U_j)/\sqrt2$, where
$$V_1=\frac{1}{\sqrt2}\binom{1}{1}\quad,\quad V_2=\frac{1}{\sqrt2}\binom{1}{-1}\quad,\quad U_1=\frac{1}{\sqrt5}\binom{2}{1}\quad,\quad U_2=\frac{1}{\sqrt5}\binom{-1}{2}$$
are the singular vectors of $C$. In this basis, with the order of speeds being $2,1,-1,-2$, the coordinates of the heat are $1/2$ each, and the line of the collision matrix corresponding to the speed 2 is $\frac{1}{10}(1,7,-7,-1)$. When there is no collision we obtain masses $1/4$ at the 4 speeds. At the first order in $t$, a collision from speed $s$ to speed $s'$, or conversely, with matrix element $R_{ss'}$, gives for $x/t$ a uniform density $-tR_{ss'}/(4|s-s'|)$ between $s$ and $s'$. Between 1 and 2 only the collisions involving the speed 2 contribute, and the density of $x/t$ there is
$$-\frac{t}{2}\left(\frac{7}{10}-\frac{7}{30}-\frac{1}{40}\right)=-\frac{53}{240}\,t$$
plus a term whose total mass is $O(t^2)$. Thus the integral in the statement is $-53t/240+O(t^2)$.
\end{proof}

Here is the density of the heat for this example, at $t=0.5$, computed with the program {\tt positivity.py}, with a narrow heater, and with the peaks at the speeds 1 and 2 being cut:

\begin{center}
\begin{tikzpicture}[xscale=7,yscale=3.4]
\draw[->] (0,0)--(1.25,0) node[right]{\small $x$};
\draw[->] (0,-.15)--(0,.65);
\node[below left] at (.5,0){\small 0.5}; \node[below right] at (1,0){\small 1};
\foreach \y in {.2,.4,.6} \draw (.008,\y)--(-.008,\y) node[left]{\small 0\y};
\begin{scope}
\clip (-.01,-.2) rectangle (1.22,.6);
\draw[magenta,very thick] plot coordinates {(0.000,0.6810)(0.005,0.6810)(0.010,0.6810)(0.015,0.6800)(0.020,0.6800)(0.025,0.6800)(0.030,0.6790)(0.035,0.6780)(0.040,0.6770)(0.045,0.6770)(0.050,0.6750)(0.055,0.6740)(0.060,0.6730)(0.065,0.6720)(0.070,0.6700)(0.075,0.6690)(0.080,0.6670)(0.085,0.6650)(0.090,0.6630)(0.095,0.6610)(0.100,0.6590)(0.105,0.6570)(0.110,0.6550)(0.115,0.6520)(0.120,0.6500)(0.125,0.6470)(0.130,0.6440)(0.135,0.6420)(0.140,0.6390)(0.145,0.6360)(0.150,0.6320)(0.155,0.6290)(0.160,0.6260)(0.165,0.6230)(0.170,0.6190)(0.175,0.6160)(0.180,0.6120)(0.185,0.6080)(0.190,0.6040)(0.195,0.6000)(0.200,0.5960)(0.205,0.5920)(0.210,0.5880)(0.215,0.5840)(0.220,0.5800)(0.225,0.5750)(0.230,0.5710)(0.235,0.5660)(0.240,0.5620)(0.245,0.5570)(0.250,0.5520)(0.255,0.5470)(0.260,0.5430)(0.265,0.5380)(0.270,0.5330)(0.275,0.5280)(0.280,0.5220)(0.285,0.5170)(0.290,0.5120)(0.295,0.5070)(0.300,0.5010)(0.305,0.4960)(0.310,0.4900)(0.315,0.4850)(0.320,0.4790)(0.325,0.4740)(0.330,0.4680)(0.335,0.4630)(0.340,0.4570)(0.345,0.4510)(0.350,0.4450)(0.355,0.4400)(0.360,0.4340)(0.365,0.4280)(0.370,0.4220)(0.375,0.4160)(0.380,0.4100)(0.385,0.4040)(0.390,0.3980)(0.395,0.3920)(0.400,0.3860)(0.405,0.3800)(0.410,0.3740)(0.415,0.3680)(0.420,0.3620)(0.425,0.3560)(0.430,0.3510)(0.435,0.3460)(0.440,0.3420)(0.445,0.3400)(0.450,0.3430)(0.455,0.3500)(0.460,0.3650)(0.465,0.3900)(0.470,0.4230)(0.475,0.4640)(0.480,0.5090)(0.485,0.5490)(0.490,0.5770)(0.495,0.5850)(0.500,0.5680)(0.505,0.5250)(0.510,0.4600)(0.515,0.3810)(0.520,0.2980)(0.525,0.2180)(0.530,0.1500)(0.535,0.0950)(0.540,0.0550)(0.545,0.0280)(0.550,0.0110)(0.555,0.0000)(0.560,-0.0050)(0.565,-0.0090)(0.570,-0.0100)(0.575,-0.0110)(0.580,-0.0120)(0.585,-0.0120)(0.590,-0.0130)(0.595,-0.0130)(0.600,-0.0130)(0.605,-0.0140)(0.610,-0.0140)(0.615,-0.0150)(0.620,-0.0150)(0.625,-0.0160)(0.630,-0.0160)(0.635,-0.0170)(0.640,-0.0170)(0.645,-0.0180)(0.650,-0.0180)(0.655,-0.0190)(0.660,-0.0190)(0.665,-0.0200)(0.670,-0.0210)(0.675,-0.0210)(0.680,-0.0220)(0.685,-0.0220)(0.690,-0.0230)(0.695,-0.0240)(0.700,-0.0240)(0.705,-0.0250)(0.710,-0.0260)(0.715,-0.0270)(0.720,-0.0280)(0.725,-0.0280)(0.730,-0.0290)(0.735,-0.0300)(0.740,-0.0310)(0.745,-0.0320)(0.750,-0.0330)(0.755,-0.0340)(0.760,-0.0350)(0.765,-0.0360)(0.770,-0.0370)(0.775,-0.0380)(0.780,-0.0390)(0.785,-0.0400)(0.790,-0.0410)(0.795,-0.0430)(0.800,-0.0440)(0.805,-0.0450)(0.810,-0.0460)(0.815,-0.0480)(0.820,-0.0490)(0.825,-0.0510)(0.830,-0.0520)(0.835,-0.0540)(0.840,-0.0550)(0.845,-0.0570)(0.850,-0.0580)(0.855,-0.0600)(0.860,-0.0620)(0.865,-0.0630)(0.870,-0.0650)(0.875,-0.0670)(0.880,-0.0690)(0.885,-0.0710)(0.890,-0.0730)(0.895,-0.0750)(0.900,-0.0770)(0.905,-0.0790)(0.910,-0.0810)(0.915,-0.0830)(0.920,-0.0840)(0.925,-0.0840)(0.930,-0.0810)(0.935,-0.0690)(0.940,-0.0430)(0.945,0.0100)(0.950,0.1080)(0.955,0.2750)(0.960,0.5380)(0.965,0.9210)(0.970,1.4360)(0.975,2.0700)(0.980,2.7800)(0.985,3.4900)(0.990,4.1040)(0.995,4.5260)(1.000,4.6830)(1.005,4.5480)(1.010,4.1480)(1.015,3.5520)(1.020,2.8570)(1.025,2.1580)(1.030,1.5320)(1.035,1.0210)(1.040,0.6390)(1.045,0.3760)(1.050,0.2080)(1.055,0.1080)(1.060,0.0530)(1.065,0.0240)(1.070,0.0100)(1.075,0.0040)(1.080,0.0020)(1.085,0.0010)(1.090,0.0000)(1.095,0.0000)(1.100,0.0000)(1.105,0.0000)(1.110,0.0000)(1.115,0.0000)(1.120,0.0000)(1.125,0.0000)(1.130,0.0000)(1.135,0.0000)(1.140,0.0000)(1.145,0.0000)(1.150,0.0000)(1.155,0.0000)(1.160,0.0000)(1.165,0.0000)(1.170,0.0000)(1.175,0.0000)(1.180,0.0000)(1.185,0.0000)(1.190,0.0000)(1.195,0.0000)(1.200,0.0000)};
\end{scope}
\node[magenta] at (.76,-.16){\small negative heat};
\end{tikzpicture}

\smallskip

{\footnotesize A heat pulse with 2 couplings, which is negative between the speeds 1 and 2.}
\end{center}

This is a mathematical example, with phonons 9 times lighter than the carriers, and we do not claim that this happens in antimony. But it shows that one needs a single coupling in Theorem 8.1.

Let us discuss now the experiments with gallium, which is also a metal with as many electrons as holes. In these experiments an ultrasound wave arrives on one face of a very pure crystal, and it produces there a wave of electrons, which is detected on the other face \cite{abb}, \cite{abf}, \cite{bbd}. Its speed is about $7\cdot10^5$ m/s at 1.7 K, which is about the Fermi velocity, and when the time between collisions decreases from $10^{-8}$ s to $10^{-9}$ s, at 5 K, this speed decreases by about $40\%$, in one of the directions \cite{abb}. The authors explain this by a passage from a wave without collisions to what they call a concentration mode, which is the analogue of ordinary sound, and for having it they need the collisions moving electrons between the 2 types of pockets to be rare.

In our language, these are the waves of the carriers alone, with slow recombination. The case of 2 equal spherical pockets, considered in \cite{abb}, is related to the second sound in a gas of phonons:

\begin{proposition}
Assume that there are only electrons and holes, having the same spherical Fermi surface, and the same Fermi velocity $v_F$, in the relaxation model with rate $\gamma$. Then the evolution of the functions which are opposite on the electrons and on the holes, as functions of the velocity, is the same as the evolution of the heat in an isotropic gas of phonons, with only one speed of sound, equal to $v_F$. In particular
$$c_{el}=\frac{v_F}{\sqrt3}\quad,\quad G=\frac{2v_F^2}{15\gamma}$$
are the speed of the waves, and their damping constant, for long wavelengths.
\end{proposition}

\begin{proof}
For degenerate carriers the functions depend only on the direction of the velocity. Consider a function equal to $f$ on the electrons, and to $-f$ on the holes. Such functions are orthogonal to $o$ and to $v_eo$, so the electric field plays no role. The momentum is a multiple of $v$ on the electrons, and its opposite on the holes, so it corresponds to $f=v$. Also, the numbers of electrons and holes correspond to $f=1$. Thus the relaxation model, on this space, is the one where $1$ and the components of $v$ are conserved, and everything else relaxes with rate $\gamma$, and this is the relaxation model for an isotropic gas of phonons with speed $v_F$. The constants are then the known ones \cite{bis}, \cite{gkr}.
\end{proof}

So, between the limit without collisions, where the electrons fly with speed $v_F$, and the limit with frequent collisions, the speed decreases by $42\%$. The program {\tt crossover.py} computes the speed in between, as a function of the frequency $\omega$. Here is the result, with the 2 points corresponding to the above times $10^{-8}$ s and $10^{-9}$ s, at the frequency of 55 MHz:

\begin{center}
\begin{tikzpicture}[xscale=2.7,yscale=9]
\draw[->] (0,.5)--(4.15,.5) node[right]{\small $\omega/\gamma$};
\draw[->] (0,.5)--(0,.95) node[above]{\small speed};
\foreach \x in {1,2,3,4} \draw (\x,.505)--(\x,.495) node[below]{\small \x};
\foreach \y/\l in {.6/0.6,.7/0.7,.8/0.8,.9/0.9} \draw (.03,\y)--(-.03,\y) node[left]{\small \l};
\draw[dashed] (0,.57735)--(4,.57735) node[right]{\small $1/\sqrt3$};
\draw[magenta,very thick] plot coordinates {(0.02,0.5775)(0.10,0.5809)(0.18,0.5879)(0.26,0.5971)(0.34,0.6073)(0.42,0.6178)(0.50,0.6282)(0.58,0.6383)(0.66,0.6481)(0.74,0.6574)(0.82,0.6664)(0.90,0.6749)(0.98,0.6831)(1.06,0.6910)(1.14,0.6985)(1.22,0.7057)(1.30,0.7127)(1.38,0.7193)(1.46,0.7258)(1.54,0.7320)(1.62,0.7380)(1.70,0.7438)(1.78,0.7494)(1.86,0.7549)(1.94,0.7602)(2.02,0.7653)(2.10,0.7703)(2.18,0.7752)(2.26,0.7799)(2.34,0.7845)(2.42,0.7890)(2.50,0.7934)(2.58,0.7977)(2.66,0.8018)(2.74,0.8059)(2.82,0.8099)(2.90,0.8138)(2.98,0.8176)(3.06,0.8214)(3.14,0.8250)(3.22,0.8286)(3.30,0.8322)(3.38,0.8356)(3.46,0.8390)(3.54,0.8424)(3.62,0.8456)(3.70,0.8488)(3.78,0.8520)(3.86,0.8551)(3.94,0.8582)};
\fill[blue] (.3456,.60803) circle(.03 and .009) (3.4558,.83884) circle(.03 and .009);
\end{tikzpicture}

\smallskip

{\footnotesize Electrons and holes alone. The speed of the waves, divided by the Fermi velocity, for a given frequency.}
\end{center}

At these 2 points the speed is $0.84\,v_F$ and $0.61\,v_F$, so it decreases by $27\%$ only, and our model does not reproduce the measured value. This is not surprising, because the Fermi surface of gallium is far from being spherical, and we have neglected the interactions between electrons, which are important in \cite{abb}. But the phenomenon is the same, and so the first half of the story, namely the electrons and holes moving without the phonons, was already observed. In gallium the second half is missing, and it would correspond to lower frequencies. We have here the following question:

\begin{question}
Can one see, in a compensated metal, the passage from the waves of electrons and holes to the waves of the whole fluid, when the frequency decreases?
\end{question}

The speed should decrease then by the factor $\sqrt{M/M_{el}}$, which grows as $T^2$ at high temperatures.

\section{The numbers for antimony}

Let us go back now to antimony. The program {\tt antimony.py} computes our constants, as follows:

\begin{enumerate}
\item For the mass of the carriers we take the average over the pockets of the mass tensors in section 1, and by adding the 2 types of pockets, we obtain 0.97 and 0.43 electron masses per pair, orthogonally to the trigonal axis, and along it.

\item For the densities of states we use the heat capacity, which gives $g_1+g_2=9.2\cdot10^{45}$ states per J and m$^3$, and we take $g_1=g_2$. If one of them is $65\%$ of the total, $c$ increases by $5\%$.

\item For the phonons we use the term in $T^3$ of the heat capacity, so $s=C/3$, and then $M$ comes from the speed $c_{ph}$ of second sound for the phonons alone, via $M_{ph}=TC_{ph}/(9c_{ph}^2)$. 
\end{enumerate}

These approximations are not very good at 10 K, where the heat capacity is already bigger than given by the term in $T^3$. Also, the Fermi energy coming from the heat capacity is 1300 K, by assuming that the pockets are parabolic, while the cyclotron resonance gives about 1000 K. Finally, the fit of the heat capacity was made below 1.1 K. So, our numbers at several K are estimates, and we expect an error of about $20\%$ on the speed $c$, and more on $a$. Here are the results, with the 2 numbers for the speeds being those in the directions orthogonal to the trigonal axis, and along the trigonal axis:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
&2 K&4 K&6 K&8 K&10 K\\
\hline
$c_0$, in km/s&0.72, 0.90&1.05, 1.03&1.07, 1.02&1.07, 1.01&1.07, 1.00\\
\hline
$c$, in km/s&140, 176&61.9, 60.7&29.2, 27.7&16.7, 15.7&10.7, 10.1\\
\hline
$a$&$2.6\cdot10^{-5}$&$2.9\cdot10^{-4}$&$1.4\cdot10^{-3}$&$4.1\cdot10^{-3}$&$9.9\cdot10^{-3}$\\
\hline
free path, in mm&3.75&0.94&0.42&0.23&0.15\\
\hline
\end{tabular}
\end{center}

The last line is the free path of the carriers for the collisions between them, extrapolated from \cite{jfb}. The phonons and the carriers have the same mass density at 2.0--2.5 K, and above this temperature the fluid is heavy, because of the phonons, and $c$ decreases quickly.

Now let us estimate the losses of momentum. For the impurities we use the resistivity of the best crystal in \cite{jfb}, which is 9.8 n$\Omega\,$cm. By assuming that all the carriers have the same collision time $\tau$ with the impurities, we obtain $\tau=3.9\cdot10^{-10}$ s, by using the inverse mass tensors. Thus $\Gamma_{el}=1/\tau$, and this is multiplied by $M_{el}/M$. For the isotopes, the rate of the phonons of frequency $\omega$ is given by the formula of Klemens \cite{kle}, which is
$$\frac{V\omega^4}{4\pi c_D^3}\sum_if_i\left(1-\frac{m_i}{\bar m}\right)^2$$
with $V$ being the volume of an atom, $c_D$ being the Debye speed, and $f_i,m_i$ being the abundances and the masses of the isotopes, and $\bar m$ the mean mass. For antimony the sum is $6.6\cdot10^{-5}$. We must average this with the weight of the momentum, and with $x=\omega/T$ this leads to the mean value of $x^4$ with respect to $x^4e^x/(e^x-1)^2$, which is $8!\,\zeta(8)/(4!\,\zeta(4))=16\pi^4=1559$. This is a big number, because the phonons of high energy carry most of the momentum. The results are as follows, along the trigonal axis, with the losses being in units of $10^7$/s, and the lengths in mm:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&4 K&6 K&8 K&10 K\\
\hline
loss from impurities&15.6&3.2&1.0&0.4\\
\hline
loss from isotopes&0.2&1.0&3.1&7.6\\
\hline
length $2c/\Gamma$ for the fast waves&0.77&1.31&0.76&0.25\\
\hline
the same, with only 1 isotope&0.78&1.71&3.03&4.74\\
\hline
length $2c_0/\Gamma$ for the slow waves&0.013&0.048&0.049&0.025\\
\hline
\end{tabular}
\end{center}

Here we have neglected the umklapp collisions of the phonons, and the scattering by the surface, so the true losses are bigger. In the directions orthogonal to the trigonal axis the lengths for the fast waves are about 2 times smaller, below 6 K. The compensation of antimony is not perfect, with the relative difference between $n$ and $p$ being $7\cdot10^{-4}$ in \cite{fya}, and by Theorem 3.3 this gives a loss too. With a resistivity of 21 n$\Omega\,$cm coming from the collisions between the particles, at 8 K, from the term in $T^2$ measured in \cite{jfb}, we obtain $\Gamma=1.5$/s, which is completely negligible. Even a difference of $10\%$ would give only $3\cdot10^4$/s. So, at such temperatures, the condition $n=p$ is much less strict than one could think, and this is because most of the momentum is in the phonons, which are neutral.

As a first conclusion, the slow second sound, with speed about 1 km/s, would be damped very quickly in the existing crystals of antimony, whatever the recombination is. The length after which its amplitude decreases by a factor $e$ is at most 0.057 mm, along the trigonal axis, with the maximum being at 6.9 K. This is in contrast with bismuth, where it was seen on 9 mm \cite{ndy}. There are 2 reasons for this difference, namely the isotopes, and the fact that there are 200 times more electrons, which see the impurities. Moreover, by Theorem 9.4 the slow waves would need a rate of recombination bigger than $\Gamma/a$, which is at least $8\cdot10^9$/s in this range of temperatures, or 100 times the values known for bismuth at 3 K.

Regarding the fast waves, we need to know if the phonons are dragged, and the rate $\theta_{el}$ for this is not known. What we can do is to fix a scale. The collisions between electrons and phonons are seen in the thermal resistivity of the electrons, which is measured in \cite{jfb}, in the orthogonal directions, and which is about $0.7\,T^2$ n$\Omega\,$cm, in electric units, with $T$ in K. By comparing with the impurities, which give 9.8 n$\Omega\,$cm and the rate $1/\tau$, we obtain the rate
$$\frac{0.7\,T^2}{9.8}\cdot\frac{1}{\tau}=1.8\cdot10^8\,T^2/{\rm s}$$
which is the one at which the heat current of the electrons relaxes. We will use this as a reference value for $\theta_{el}$. The true value can be different, because a part of this resistivity comes from the collisions between electrons, and because the heat current and the momentum do not relax in the same way. With $\theta_{ph}=\theta_{el}M_{el}/M_{ph}$ the program {\tt dragging.py} obtains the following numbers, along the trigonal axis, with the rates being in units of $10^7$/s:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
&4 K&6 K&8 K&10 K\\
\hline
mass of the phonons, divided by that of the carriers&15&78&247&603\\
\hline
reference value for $\theta_{ph}$&19&8.4&4.7&3.0\\
\hline
total loss $\Gamma$&15.8&4.2&4.1&8.0\\
\hline
the same, with only 1 isotope&15.6&3.2&1.0&0.4\\
\hline
length $c/\theta_{ph}$, in mm&0.32&0.33&0.33&0.33\\
\hline
\end{tabular}
\end{center}

The last line is almost constant, because $c$ and $\theta_{ph}$ both decrease as $T^{-2}$. So, if the reference value is correct, the crystal must be longer than 0.33 mm, by a good factor, for the phonons to be dragged, and this must be compared with the lengths $2c/\Gamma$ from the previous table. For the existing crystals the best temperature is 6 K, where the 2 lengths are 0.33 mm and 1.31 mm. This is just at the limit, and the pulse is broad. For a crystal with only one isotope, as those in \cite{skc}, but as pure as those in \cite{jfb}, the lengths are 0.33 mm and 3.03 mm at 8 K, and 0.33 mm and 4.74 mm at 10 K, so the situation is better.

The other unknown is the recombination, which limits the fast waves to lengths of order $2c/r$, when $a$ is small. With the time $1/r=2.5\cdot10^{-8}$ s, as for bismuth at low temperatures \cite{lop}, this length is 1.4 mm at 6 K, and 0.8 mm at 8 K, which is comparable with the other lengths above. However, the time of recombination decreases when the temperature increases, so we are led to the following question:

\begin{question}
What is the time of recombination of the electrons and holes in antimony, between $4$ K and $10$ K?
\end{question}

In antimony, without losses, the waves of electrons and holes alone are separated from the waves of the whole fluid by a region without waves above 3.4 K along the trigonal axis, and above 4.3 K in the orthogonal directions, because this is where the mass of the phonons is 8 times that of the carriers, as in Theorem 10.2. However, this must be taken with care. At 8 K, and for the reference value, this region is that of the wave numbers between 6.0 and 24.0 per mm, and by multiplying by the free path of the carriers, we obtain numbers between 1.4 and 5.6. So, at such wavelengths the electrons and holes do not have enough time for reaching a local equilibrium, and we are at the limit of our model.

\section{Heat pulses in antimony}

Let us discuss now what should be seen in an experiment. We first consider a heat pulse. By Theorem 5.1, the part of the heat which travels with the wave is $0.14\%$ at 6 K, and $0.4\%$ at 8 K. So, for an ideal crystal there is a small precursor, arriving at the time $L/c$, which is 36 ns for 1 mm at 6 K, along the trigonal axis, and 128 ns for 2 mm at 8 K. The main part of the heat arrives by diffusion, much later. For estimating this, at 10 K the resistivity is 43 n$\Omega\,$cm, for the best crystal in \cite{jfb}, and the law of Wiedemann and Franz gives about 570 W/Km for the electrons and holes. By dividing by the heat capacity we obtain a diffusivity of 0.05 m$^2$/s, to which one should add the contribution of the phonons, which is of the same type. The corresponding time $L^2/(2D)$ is 10 $\mu$s for 1 mm, and so the precursor arrives much earlier than the heat. This is the good news about it, its size being the bad news.

With a pulse creating pairs of electrons and holes the situation is much better, because almost all the pairs travel with the wave. A pulse of light can do this, but it heats the crystal too, and the response of antimony to light is complicated \cite{wal}. So, we look now at the number of pairs at the opposite face, as a function of time. We use the system from section 10, together with the heat, and with the losses of the carriers and of the phonons from section 11, but without recombination. We take a source of width 0.01 mm, and we add by hand the spreading due to the damping $G$, which is the same for all the components of the signal. For $G$ we use the collisions of the carriers, with the formula
$$G=\frac{1}{2M}\cdot\frac{4}{15}\cdot2n\cdot2\varepsilon_F\cdot\tau_{ee}$$
corresponding to isotropic pockets, having Fermi energy $\varepsilon_F$, and with $\tau_{ee}$ being the free path in section 11, divided by $4\cdot10^5$ m/s. The signal is in units where 1 is the number of pairs for a uniform distribution over the length $L$, for a half-space, without reflection. All this is done by the programs {\tt dragging.py} and {\tt pictures.py}, and when the exchange of momentum is instantaneous, we use the explicit solution of the system in Theorem 7.1, with $r=0$.

Here is the result for an existing crystal, having $L=1$ mm, at 6 K, along the trigonal axis. We have 3 curves, namely for an exchange of momentum which is instantaneous, as in sections 7--9, then given by the reference value from section 11, and then equal to $30\%$ of it:

\begin{center}
\begin{tikzpicture}[xscale=.105,yscale=2.2]
\draw[->] (0,0)--(96,0) node[right]{\small ns};
\draw[->] (0,0)--(0,1.7);
\foreach \x in {20,40,60,80} \draw (\x,.03)--(\x,-.03) node[below]{\small \x};
\foreach \y/\l in {.5/0.5,1/1,1.5/1.5} \draw (.5,\y)--(-.5,\y) node[left]{\small \l};
\draw[brown,thick] plot coordinates {(0.0,0.0000)(1.4,0.0000)(2.9,0.0000)(4.3,0.0150)(5.8,0.0730)(7.2,0.1420)(8.7,0.2080)(10.1,0.2660)(11.6,0.3150)(13.0,0.3560)(14.4,0.3900)(15.9,0.4180)(17.3,0.4410)(18.8,0.4600)(20.2,0.4750)(21.7,0.4870)(23.1,0.4960)(24.6,0.5030)(26.0,0.5090)(27.4,0.5130)(28.9,0.5150)(30.3,0.5170)(31.8,0.5170)(33.2,0.5170)(34.7,0.5160)(36.1,0.5150)(37.6,0.5130)(39.0,0.5110)(40.4,0.5080)(41.9,0.5050)(43.3,0.5020)(44.8,0.4980)(46.2,0.4950)(47.7,0.4910)(49.1,0.4870)(50.6,0.4840)(52.0,0.4800)(53.5,0.4760)(54.9,0.4720)(56.3,0.4680)(57.8,0.4640)(59.2,0.4600)(60.7,0.4560)(62.1,0.4520)(63.6,0.4480)(65.0,0.4440)(66.5,0.4400)(67.9,0.4360)(69.3,0.4330)(70.8,0.4290)(72.2,0.4250)(73.7,0.4220)(75.1,0.4180)(76.6,0.4150)(78.0,0.4110)(79.5,0.4080)(80.9,0.4050)(82.3,0.4010)(83.8,0.3980)(85.2,0.3950)(86.7,0.3920)(88.1,0.3890)(89.6,0.3860)(91.0,0.3830)(92.5,0.3800)(93.9,0.3780)};
\draw[blue,thick] plot coordinates {(0.0,0.0000)(1.4,0.0000)(2.9,0.0000)(4.3,0.0000)(5.8,0.0040)(7.2,0.0180)(8.7,0.0460)(10.1,0.0840)(11.6,0.1310)(13.0,0.1820)(14.4,0.2340)(15.9,0.2860)(17.3,0.3360)(18.8,0.3820)(20.2,0.4240)(21.7,0.4610)(23.1,0.4940)(24.6,0.5230)(26.0,0.5470)(27.4,0.5660)(28.9,0.5820)(30.3,0.5950)(31.8,0.6040)(33.2,0.6110)(34.7,0.6140)(36.1,0.6160)(37.6,0.6160)(39.0,0.6140)(40.4,0.6110)(41.9,0.6060)(43.3,0.6000)(44.8,0.5940)(46.2,0.5870)(47.7,0.5800)(49.1,0.5720)(50.6,0.5630)(52.0,0.5550)(53.5,0.5470)(54.9,0.5380)(56.3,0.5300)(57.8,0.5210)(59.2,0.5130)(60.7,0.5050)(62.1,0.4970)(63.6,0.4890)(65.0,0.4820)(66.5,0.4740)(67.9,0.4670)(69.3,0.4610)(70.8,0.4540)(72.2,0.4480)(73.7,0.4420)(75.1,0.4360)(76.6,0.4300)(78.0,0.4250)(79.5,0.4190)(80.9,0.4150)(82.3,0.4100)(83.8,0.4050)(85.2,0.4010)(86.7,0.3970)(88.1,0.3930)(89.6,0.3890)(91.0,0.3850)(92.5,0.3810)(93.9,0.3780)};
\draw[magenta,very thick] plot coordinates {(0.0,0.0000)(0.6,0.0000)(1.2,0.0000)(1.8,0.0000)(2.4,0.0000)(3.0,0.0000)(3.6,0.0000)(4.2,0.0000)(4.8,0.0000)(5.4,0.0000)(6.0,0.0000)(6.6,0.0000)(7.2,0.0000)(7.8,0.0000)(8.4,0.0000)(9.0,0.0000)(9.6,0.0000)(10.2,0.0000)(10.8,0.0000)(11.4,0.0000)(12.0,0.0000)(12.6,0.0000)(13.2,0.0000)(13.8,0.0000)(14.4,0.0000)(15.0,0.0000)(15.7,0.0000)(16.3,0.0000)(16.9,0.0000)(17.5,0.0000)(18.1,0.0000)(18.7,0.0000)(19.3,0.0000)(19.9,0.0010)(20.5,0.0020)(21.1,0.0040)(21.7,0.0070)(22.3,0.0130)(22.9,0.0220)(23.5,0.0350)(24.1,0.0550)(24.7,0.0830)(25.3,0.1200)(25.9,0.1680)(26.5,0.2270)(27.1,0.2990)(27.7,0.3830)(28.3,0.4770)(28.9,0.5800)(29.5,0.6900)(30.1,0.8030)(30.7,0.9160)(31.3,1.0260)(31.9,1.1290)(32.5,1.2230)(33.1,1.3040)(33.7,1.3700)(34.3,1.4210)(34.9,1.4550)(35.5,1.4730)(36.1,1.4760)(36.7,1.4640)(37.3,1.4380)(37.9,1.4020)(38.5,1.3560)(39.1,1.3040)(39.7,1.2460)(40.3,1.1850)(40.9,1.1230)(41.5,1.0600)(42.1,0.9990)(42.7,0.9400)(43.3,0.8840)(43.9,0.8320)(44.5,0.7830)(45.1,0.7390)(45.7,0.6990)(46.3,0.6630)(46.9,0.6310)(47.6,0.6030)(48.2,0.5780)(48.8,0.5560)(49.4,0.5370)(50.0,0.5210)(50.6,0.5070)(51.2,0.4950)(51.8,0.4840)(52.4,0.4750)(53.0,0.4680)(53.6,0.4610)(54.2,0.4560)(54.8,0.4510)(55.4,0.4470)(56.0,0.4430)(56.6,0.4400)(57.2,0.4370)(57.8,0.4340)(58.4,0.4320)(59.0,0.4300)(59.6,0.4280)(60.2,0.4260)(60.8,0.4250)(61.4,0.4230)(62.0,0.4210)(62.6,0.4200)(63.2,0.4190)(63.8,0.4170)(64.4,0.4160)(65.0,0.4150)(65.6,0.4130)(66.2,0.4120)(66.8,0.4110)(67.4,0.4100)(68.0,0.4080)(68.6,0.4070)(69.2,0.4060)(69.8,0.4050)(70.4,0.4040)(71.0,0.4020)(71.6,0.4010)(72.2,0.4000)(72.8,0.3990)(73.4,0.3980)(74.0,0.3970)(74.6,0.3960)(75.2,0.3950)(75.8,0.3940)(76.4,0.3920)(77.0,0.3910)(77.6,0.3900)(78.2,0.3890)(78.9,0.3880)(79.5,0.3870)(80.1,0.3860)(80.7,0.3850)(81.3,0.3840)(81.9,0.3830)(82.5,0.3820)(83.1,0.3810)(83.7,0.3800)(84.3,0.3790)(84.9,0.3780)(85.5,0.3770)(86.1,0.3760)(86.7,0.3760)(87.3,0.3750)(87.9,0.3740)(88.5,0.3730)(89.1,0.3720)(89.7,0.3710)(90.3,0.3700)(90.9,0.3690)(91.5,0.3680)(92.1,0.3670)(92.7,0.3660)(93.3,0.3660)(93.9,0.3650)};
\node[magenta] at (54,1.3){\small instantaneous};
\node[blue] at (66,.67){\small reference};
\node[brown] at (6,.56){\small $30\%$};
\end{tikzpicture}

\smallskip

{\footnotesize The pairs of electrons and holes arriving after 1 mm of antimony at 6 K, for 3 rates of the exchange of momentum.}
\end{center}

We can see that in the first case there is a clear pulse, at the time $L/c=36$ ns, and that for the other rates this pulse is broad, and a part of the pairs arrive earlier, without dragging the phonons. Recombination would multiply these numbers by a factor of about $e^{-rt/2}$ for the wave, which is $1/2$ for $1/r=25$ ns. So, if the exchange of momentum is not faster than the reference value, the existing crystals are not good enough for seeing clearly the wave from 1969.

Here is now the result for a crystal having only one isotope, with the same impurities, with $L=2$ mm, and at 8 K:

\begin{center}
\begin{tikzpicture}[xscale=.0295,yscale=1.15]
\draw[->] (0,0)--(338,0) node[right]{\small ns};
\draw[->] (0,0)--(0,3.9);
\foreach \x in {100,200,300} \draw (\x,.05)--(\x,-.05) node[below]{\small \x};
\foreach \y in {1,2,3} \draw (2,\y)--(-2,\y) node[left]{\small \y};
\draw[brown,thick] plot coordinates {(0.0,0.0000)(5.1,0.0000)(10.2,0.0000)(15.3,0.0030)(20.4,0.0190)(25.5,0.0500)(30.6,0.0920)(35.7,0.1390)(40.9,0.1890)(46.0,0.2380)(51.1,0.2840)(56.2,0.3270)(61.3,0.3660)(66.4,0.4010)(71.5,0.4320)(76.6,0.4590)(81.7,0.4820)(86.8,0.5030)(91.9,0.5200)(97.0,0.5350)(102.1,0.5470)(107.2,0.5560)(112.4,0.5640)(117.5,0.5700)(122.6,0.5740)(127.7,0.5770)(132.8,0.5780)(137.9,0.5790)(143.0,0.5780)(148.1,0.5760)(153.2,0.5740)(158.3,0.5710)(163.4,0.5670)(168.5,0.5630)(173.6,0.5580)(178.7,0.5530)(183.9,0.5480)(189.0,0.5430)(194.1,0.5370)(199.2,0.5310)(204.3,0.5250)(209.4,0.5190)(214.5,0.5120)(219.6,0.5060)(224.7,0.5000)(229.8,0.4940)(234.9,0.4870)(240.0,0.4810)(245.1,0.4750)(250.2,0.4690)(255.3,0.4630)(260.5,0.4570)(265.6,0.4510)(270.7,0.4460)(275.8,0.4400)(280.9,0.4350)(286.0,0.4290)(291.1,0.4240)(296.2,0.4190)(301.3,0.4140)(306.4,0.4090)(311.5,0.4050)(316.6,0.4000)(321.7,0.3960)(326.8,0.3910)(332.0,0.3870)};
\draw[blue,thick] plot coordinates {(0.0,0.0000)(5.1,0.0000)(10.2,0.0000)(15.3,0.0000)(20.4,0.0000)(25.5,0.0010)(30.6,0.0040)(35.7,0.0110)(40.9,0.0260)(46.0,0.0510)(51.1,0.0860)(56.2,0.1300)(61.3,0.1830)(66.4,0.2420)(71.5,0.3050)(76.6,0.3700)(81.7,0.4340)(86.8,0.4960)(91.9,0.5530)(97.0,0.6040)(102.1,0.6490)(107.2,0.6870)(112.4,0.7180)(117.5,0.7420)(122.6,0.7590)(127.7,0.7700)(132.8,0.7750)(137.9,0.7740)(143.0,0.7700)(148.1,0.7610)(153.2,0.7490)(158.3,0.7350)(163.4,0.7180)(168.5,0.7000)(173.6,0.6810)(178.7,0.6620)(183.9,0.6420)(189.0,0.6220)(194.1,0.6030)(199.2,0.5840)(204.3,0.5660)(209.4,0.5480)(214.5,0.5310)(219.6,0.5160)(224.7,0.5010)(229.8,0.4860)(234.9,0.4730)(240.0,0.4610)(245.1,0.4500)(250.2,0.4390)(255.3,0.4290)(260.5,0.4200)(265.6,0.4120)(270.7,0.4040)(275.8,0.3970)(280.9,0.3910)(286.0,0.3850)(291.1,0.3790)(296.2,0.3740)(301.3,0.3690)(306.4,0.3650)(311.5,0.3610)(316.6,0.3570)(321.7,0.3530)(326.8,0.3500)(332.0,0.3470)};
\draw[magenta,very thick] plot coordinates {(0.0,0.0000)(2.1,0.0000)(4.3,0.0000)(6.4,0.0000)(8.5,0.0000)(10.6,0.0000)(12.8,0.0000)(14.9,0.0000)(17.0,0.0000)(19.2,0.0000)(21.3,0.0000)(23.4,0.0000)(25.5,0.0000)(27.7,0.0000)(29.8,0.0000)(31.9,0.0000)(34.0,0.0000)(36.2,0.0000)(38.3,0.0000)(40.4,0.0000)(42.6,0.0000)(44.7,0.0000)(46.8,0.0000)(48.9,0.0000)(51.1,0.0000)(53.2,0.0000)(55.3,0.0000)(57.5,0.0000)(59.6,0.0000)(61.7,0.0000)(63.8,0.0000)(66.0,0.0000)(68.1,0.0000)(70.2,0.0000)(72.3,0.0000)(74.5,0.0000)(76.6,0.0000)(78.7,0.0000)(80.9,0.0000)(83.0,0.0000)(85.1,0.0000)(87.2,0.0000)(89.4,0.0000)(91.5,0.0000)(93.6,0.0000)(95.8,0.0000)(97.9,0.0000)(100.0,0.0010)(102.1,0.0050)(104.3,0.0160)(106.4,0.0460)(108.5,0.1130)(110.7,0.2500)(112.8,0.4900)(114.9,0.8630)(117.0,1.3710)(119.2,1.9770)(121.3,2.6030)(123.4,3.1430)(125.5,3.5000)(127.7,3.6130)(129.8,3.4750)(131.9,3.1330)(134.1,2.6670)(136.2,2.1630)(138.3,1.6910)(140.4,1.2950)(142.6,0.9920)(144.7,0.7760)(146.8,0.6330)(149.0,0.5440)(151.1,0.4910)(153.2,0.4610)(155.3,0.4450)(157.5,0.4360)(159.6,0.4310)(161.7,0.4280)(163.8,0.4260)(166.0,0.4240)(168.1,0.4230)(170.2,0.4210)(172.4,0.4200)(174.5,0.4180)(176.6,0.4170)(178.7,0.4160)(180.9,0.4140)(183.0,0.4130)(185.1,0.4120)(187.3,0.4100)(189.4,0.4090)(191.5,0.4080)(193.6,0.4060)(195.8,0.4050)(197.9,0.4040)(200.0,0.4030)(202.2,0.4010)(204.3,0.4000)(206.4,0.3990)(208.5,0.3980)(210.7,0.3970)(212.8,0.3950)(214.9,0.3940)(217.0,0.3930)(219.2,0.3920)(221.3,0.3910)(223.4,0.3900)(225.6,0.3880)(227.7,0.3870)(229.8,0.3860)(231.9,0.3850)(234.1,0.3840)(236.2,0.3830)(238.3,0.3820)(240.5,0.3810)(242.6,0.3800)(244.7,0.3790)(246.8,0.3780)(249.0,0.3770)(251.1,0.3750)(253.2,0.3740)(255.3,0.3730)(257.5,0.3720)(259.6,0.3710)(261.7,0.3700)(263.9,0.3690)(266.0,0.3680)(268.1,0.3670)(270.2,0.3670)(272.4,0.3660)(274.5,0.3650)(276.6,0.3640)(278.8,0.3630)(280.9,0.3620)(283.0,0.3610)(285.1,0.3600)(287.3,0.3590)(289.4,0.3580)(291.5,0.3570)(293.7,0.3560)(295.8,0.3550)(297.9,0.3550)(300.0,0.3540)(302.2,0.3530)(304.3,0.3520)(306.4,0.3510)(308.5,0.3500)(310.7,0.3490)(312.8,0.3490)(314.9,0.3480)(317.1,0.3470)(319.2,0.3460)(321.3,0.3450)(323.4,0.3440)(325.6,0.3440)(327.7,0.3430)(329.8,0.3420)(332.0,0.3410)};
\node[magenta] at (185,2.6){\small instantaneous};
\node[blue] at (222,1){\small reference};
\node[brown] at (25,.7){\small $30\%$};
\end{tikzpicture}

\smallskip

{\footnotesize The same for 2 mm of antimony at 8 K, with only one isotope.}
\end{center}

Here the loss of momentum is small, and the problem is the exchange of momentum with the phonons. For the reference value the pulse is still broad, with its maximum at 133 ns, close to the expected 128 ns, but with a width which is bigger than this. Longer crystals would be better from this point of view, but then the recombination is a problem. In conclusion, in our model the wave from 1969 is at the limit of what can be seen in antimony. The best chance would be to use crystals of 2--4 mm, having one isotope, around 8 K, and to compare the signals at several temperatures. What is really needed is a measurement of $\theta_{ph}$ and $r$. We have here the following question, for the experimentalists:

\begin{question}
Is there a compensated metal, antimony or another one, where the electrons drag the phonons quickly enough, and where the impurities are few enough, for the wave from $1969$ to be seen as a narrow pulse?
\end{question}

As explained in section 10, what we need is $\theta_{ph}>>\Gamma$, together with a slow recombination. The speed of the pulse should decrease as $T^{-2}$, when the temperature increases, and this is a good way of recognizing the wave, because the electrons and holes moving alone have a speed which depends much less on the temperature, and the phonons alone are 10 times slower.

Let us end with a comparison. In bismuth, where the electrons are very few, the heat is carried by the wave, with a speed below 1 km/s. In antimony the waves are more than 10 times faster, but they belong to the electrons and holes, and the heat mostly ignores them. As explained in Theorem 5.2, what the heat sees is always the small speed $c_0$. Regarding the mathematics, we have seen that the pulses are positive when there is only one coupling between the even and the odd variables, and that this can fail for 2 couplings. It would be interesting to know if the heat is positive in the full kinetic model, and to have the analogue of Theorem 6.1 for the true collisions, which have no gap. Finally, the systems that we studied appear in several parts of physics, from the ionized gases to the viscoelastic materials, and we can hope that our results on the windows, and on the pulses, will be useful there too.

\end{document}